\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}
\title[Secondary terms for rational points on quadrics]{Secondary terms in counting rational points of bounded height on quadrics}
\author{Axiom Math}
\hypersetup{
 pdftitle={Secondary terms in counting rational points of bounded height on quadrics},
 pdfauthor={Axiom Math},
 pdfkeywords={Rational points, quadratic forms, projective height, circle method, secondary terms}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathbb A}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\der}{\mathcal D_R}
\newcommand{\OO}{\mathcal O}
\newcommand{\Nm}{\mathrm N}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\covol}{covol}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Var}{Var}
\allowdisplaybreaks[2]

\begin{document}
\begin{abstract}
We prove that the number of rational points of maximum height at most
$B$ on a nonsingular rational quadric in $n\ge4$ variables has an explicit
two-term asymptotic whenever the quadric has a rational point. On a split
surface the two terms are constant multiples of $B^2\log B$ and $B^2$.
In every other case the leading term is $cB^{n-2}$, and we determine the
correction with error $o(B^{n-3})$. Even for integral $B$, no constant
multiple of $B^{n-3}$ gives this precision. After division by $B^{n-3}$
the correction is a uniform limit of periodic sequences on the integers
for $n\ge7$, but is unbounded on a nonsplit surface.
This paper was generated by AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle
\enlargethispage{2pt}

\section{Introduction}\label{sec:intro}
The height of a rational point of projective space is the largest
absolute value of the coordinates of a primitive integral representative.
Let $Q$ be a nonsingular quadratic form with rational coefficients in
$n\ge4$ variables, and let $N(B)$ be the number of rational points of
height at most $B$ on the quadric $Q=0$. Counting these points amounts to
counting the primitive integral zeros of $Q$ in a closed cube of side
$2B$, with opposite vectors identified. We determine the second term in
the asymptotic expansion of $N(B)$.

For a smooth weight, Heath-Brown's form of the circle method \cite{HB}
gives an asymptotic formula for the number of zeros of $Q$, and the
leading term of $N(B)$ follows by approximating the cube with smooth
weights and passing to the limit. The secondary terms of smooth counts
are also known, since Getz \cite[Theorems~1.1 and~3.3]{Getz} expressed
them for even $n$ by
residues indexed by the rational points of the reciprocal quadric
$\xi^tJ^{-1}\xi=0$, where $J$ is the matrix of $Q$, and Tran \cite{Tran}
obtained them for odd $n$. For the sharp cube, Schindler
\cite{Schindler} proved expansions of higher order for forms of
arbitrary degree under a rank condition, which requires $n>20$ for two
terms on a nonsingular quadric.

Counting points by height, however, requires the sharp cube, and each
time $B$ passes an integer the cube acquires a whole layer of lattice
points on its faces. A smooth weight averages these layers away, whereas
the second term of $N(B)$ must account for them.

Because of these layers, $N(B)$ has no second term of the form
$b_0B^{d-1}$ as a function of real $B$. Write $d=n-2$ and suppose that
the leading term is $cB^d$ with $c>0$; between $m$ and $m+1/2$ this term
grows by about $dc\,m^{d-1}/2$, while the count does not change. At
integer heights the boundary of the cube always occupies the same
position relative to the lattice, so one might still expect a second
term $b_0m^{d-1}$ along the integers. We show that this fails for every
quadric with such a leading term, because a constant second coefficient
would prescribe how often a prime divides the height, whereas the actual
frequencies depend on the reductions of the quadric and of its sections
by coordinate hyperplanes.

\subsection{The height and the equation}
After clearing denominators, dividing out the common content and making
the first nonzero coefficient in lexicographic order positive, we write
\begin{equation}\label{eq:model}
 Q(x)=\tfrac12 x^tJx,\qquad J=J^t\in M_n(\Z),\quad J_{ii}\in2\Z,
 \quad \det J\ne0,\qquad d\coloneqq n-2,\quad C\coloneqq[-1,1]^n.
\end{equation}
For $[x]\in\PP^{n-1}(\Q)$ we choose either primitive integral lift $x$,
and for real $B\ge1$ we put
\begin{equation}\label{eq:count}
 H([x])\coloneqq\norm{x},\qquad
 N(B)\coloneqq\#\{[x]\in\PP^{n-1}(\Q):Q(x)=0,\ H([x])\le B\}.
\end{equation}
together with $N(0)\coloneqq0$. The height is always measured in these
original coordinates, even when we parametrize the quadric after a
rational change of variables. Since the anticanonical height on the
quadric is $H^d$, a count with the bound $H^d\le T_{\mathrm H}$ follows by
the substitution $B=T_{\mathrm H}^{1/d}$.

We call $Q$ soluble if $Q=0$ has a rational projective point, since
otherwise $N(B)=0$ identically. Solubility can be decided by a finite
computation at the real place and at the primes $p\mid2\det J$, which we
call bad, the remaining primes being good; for $n\ge5$ it suffices to
test indefiniteness. When $n=4$, a soluble surface is isomorphic over
$\Q$ to the surface $x_1x_4=x_2x_3$ by a projective linear change of
coordinates precisely when $\det J$ is a rational square, and we then
call the surface split and otherwise nonsplit.

\subsection{Split surfaces}
On the surface $x_1x_4=x_2x_3$ the height is the product of the heights
of two points of $\PP^1(\Q)$. Each factor contributes a quadratic count,
so that summing over the first factor against the inverse square of its
height produces a logarithm. Because a change of projective coordinates
can destroy this product formula and change both coefficients in the
asymptotic, we use a parametrization that keeps the original height.

\begin{theorem}\label{thm:split}
Suppose that $Q$ is soluble, $n=4$ and $\det J$ is a rational square.
Then
\begin{equation}\label{eq:split}
 N(B)=aB^2\log B+bB^2+O_Q(B^{3/2}\log(2B)),\qquad a>0.
\end{equation}
The constants are given by \eqref{eq:ab} at $h=(1,1,1,1)$, or
equivalently by the residue limits \eqref{eq:abres}.
\end{theorem}

We prove the theorem more generally for the boxes $|x_i|\le h_iB$ with
$1/2\le h_i\le2$, with an error term uniform in $h$ and coefficients
that depend continuously on $h$. For smooth weights on a split surface,
Heath-Brown obtained a two-term formula whose main terms have the same
orders as in \eqref{eq:split} \cite[Theorems~6 and~7]{HB}. On the
determinant surface the constants are as follows.

\begin{corollary}\label{cor:determinant}
For $Q(x)=x_1x_4-x_2x_3$ the coefficients in \eqref{eq:split} are
\[
 a=\frac{8}{\zeta(2)^2},\qquad
 b=\frac{16}{\zeta(2)^2}
 \left(\gamma_{\rm E}-\frac{\zeta'(2)}{\zeta(2)}-\frac14\right),
\]
where $\gamma_{\rm E}$ is Euler's constant.
\end{corollary}

Here the two finite parts in \eqref{eq:ab}, one for each ruling of the
surface, are equal. After passing to primitive vectors up to sign,
Corollary~\ref{cor:determinant} becomes a count of singular $2\times2$
integer matrices with entries bounded by $B$. This count goes back to
Ayyad, Cochrane and Zheng \cite{ACZ}, who count the solutions in positive
integers; as Afifurrahman notes \cite[(1.3)]{Afif}, their result gives
the count in the box with the smaller error $O(B^{19/13}(\log B)^{7/13})$,
and Chapman and Mudgal discuss the same count in \cite[(1.9)]{CM}.

\subsection{The remaining quadrics}
In every other soluble case the leading term has the form $cB^d$, and a
unit change in $B$ changes it by an amount of order $B^{d-1}$. Our next
result gives the correction at this scale with a power saving, by a
formula depending only on $B$ and the coefficients in \eqref{eq:model}.

\begin{theorem}\label{thm:main}
Suppose that $Q$ is soluble and that either $n\ge5$ or $n=4$ and
$\det J$ is not a rational square. Then
\begin{equation}\label{eq:main}
 N(B)=cB^d+B^{d-1}P_Q(B)+\mathcal E_Q(B),\qquad c>0.
\end{equation}
The constant $c$ is given by \eqref{eq:constant}. For every $\eps>0$
the correction and the remainder satisfy the following bounds.
\[
\begin{array}{c|c|c|c}
 n&\text{formula for }P_Q& |P_Q(B)|\ll_{Q,\eps}&|\mathcal E_Q(B)|\ll_Q\\ \hline
 4&\eqref{eq:lowP}&B^{1/2+\eps}&B^{d-1-1/40}\\
 5,6&\eqref{eq:lowP}&B^\eps&B^{d-1-1/40}\\
 \ge7&\eqref{eq:faceP}&1&B^{\max(n/2,n-4)}\log^{2n+3}(2B)
\end{array}
\]
For $n\ge7$ we have
\[
 P_Q(B)=P_Q(\lfloor B\rfloor)-dc\{B\},\qquad
 \{B\}\coloneqq B-\lfloor B\rfloor.
\]
On the positive integers $P_Q$ is then a uniform limit of periodic
sequences and has mean $dc/2$.
\end{theorem}

The second summand in \eqref{eq:main} is $o(B^d)$ in every case, and
the remainder is $o(B^{d-1})$ for every $B$, smaller than the expected
number of points in one height layer even where the correction is small.
For $n\ge7$ the correction is a sum over the faces of the cube, in which
each face contributes an integral times an arithmetic sum. For
$4\le n\le6$ it involves finitely many Fourier frequencies and
derivatives at the endpoints of the cube, together with scalar series.

Together, Theorems~\ref{thm:split} and~\ref{thm:main} cover every
$n\ge4$, whereas Schindler's expansions for sharp boxes require $n>20$
\cite[Theorems~1.1--1.2, (1.3) and \S8]{Schindler}. Her affine formula
\cite[Theorem~1.1]{Schindler} also uses half-open intervals, and the
closed intervals in \eqref{eq:count} change the second term, because a
lattice point at a lower endpoint contributes $+1/2$ rather than $-1/2$
to the endpoint correction. For smooth weights, Getz separates the
secondary terms from the contributions of the boundary of a box
\cite[\S1.3]{Getz}. For the full integral lattice over $\Q$ and even
$n>4$, his formula can contain a term of order $X^{n/2}$ when
$(-1)^{n/2}\det J$ is a square, and its exponent equals $n-3$ for $n=6$
and is smaller for even $n\ge8$. On a nonsplit surface his error
$O_{Q,f,\eps}(X^{1+\eps})$ does not resolve a term of order $X$, and for
odd $n$ the smooth secondary term of Tran \cite{Tran} has order
$X^{(n-1)/2}$.

Theorem~\ref{thm:main} applies in particular to the Klein quadric
$x_1x_6-x_2x_5+x_3x_4=0$ in $\PP^5$, the orthogonal sum of three
hyperbolic planes. Through the Pl\"ucker embedding its rational points
correspond to the primitive rank-two sublattices of $\Z^4$, and the
Euclidean norm of the Pl\"ucker coordinates is the determinant of the
lattice. Schmidt counted these lattices by determinant \cite{Schmidt},
and Wurzinger obtains an explicit secondary term in Schmidt's formula
from an exact count at fixed determinant \cite{Wurzinger}. For the
maximum height of the Pl\"ucker coordinates, Theorem~\ref{thm:main} with
$n=6$ gives the two-term count instead.

\subsection{Fluctuations at integer heights}
For smooth weights, and on split surfaces, the second coefficient is
constant. On every other quadric the obstruction to a constant second
coefficient persists after we restrict $B$ to the integers, and on a
nonsplit surface even the number of points in a single height layer can
exceed any fixed multiple of its expected order of magnitude.

\begin{theorem}\label{thm:obstruction}
Under the hypotheses of Theorem~\ref{thm:main} there is no $b_0\in\R$
such that, as $m$ tends to infinity through the positive integers,
\begin{equation}\label{eq:impossible}
 N(m)=cm^d+b_0m^{d-1}+o(m^{d-1}).
\end{equation}
If $n=4$, then
\[
 \sup_{m\in\Z_{\ge1}}\frac{N(m)-N(m-1)}m=\infty.
\]
In particular $P_Q(m)$ is unbounded in this case.
\end{theorem}

For $n\ge7$ the fluctuations occur on entire arithmetic progressions and
are centered at the mean of $P_Q$ on the integers. By contrast, the mean
of $P_Q(B)$ over real $B$ is zero, as one sees by integrating the formula
for $P_Q(B)$ in Theorem~\ref{thm:main} over each interval $[m,m+1)$.

\begin{corollary}\label{cor:progressions}
Suppose that $Q$ is soluble and $n\ge7$. There are two arithmetic
progressions of positive integers and a number $\eps_0>0$ such that
\[
 \frac{N(m)-cm^d}{m^{d-1}}-\frac{dc}{2}
\]
is greater than $\eps_0$ on the first progression and less than
$-\eps_0$ on the second, for all sufficiently large $m$ in each.
\end{corollary}
\begin{proof}
By Theorems~\ref{thm:main} and~\ref{thm:obstruction}, the sequence
$P_Q(m)-dc/2$ has mean zero and is not identically zero. If it has
value $v\ne0$ at some integer, approximate it uniformly within $|v|/4$
by a periodic sequence. Along the corresponding residue class modulo
the period, the original sequence has the sign of $v$ and magnitude
at least $|v|/2$. Since this class has positive density, the mean can
be zero only if the opposite sign occurs as well. Applying the same
argument there gives the second progression. The normalized error in
\eqref{eq:main} tends to zero, so the two bounds persist with a smaller
positive constant.
\end{proof}

\subsection{Comparison with smooth counts}
Getz's residue formulas concern the integral zeros of $Q$ of all
contents, counted with a fixed Schwartz weight $f$, which we write
without adelic notation as
\[
 M_f(X)\coloneqq\sum_{\substack{x\in\Z^n\\Q(x)=0}} f(x/X).
\]
For even $n$ in Theorem~\ref{thm:main}, let $\mathfrak R(f)$ be the
coefficient of $X^d$ in Getz's formula \cite[Theorem~1.1]{Getz} for
$M_f(X)$, and on a split surface let $A_f$ and $C_f$ be the coefficients
of $X^2\log X$ and $X^2$, respectively.

\begin{proposition}\label{prop:introres}
Let $0<\eta<1/2$. For each $i$ choose an independent random variable
$h_i$ with a smooth probability density compactly supported in
$(1-\eta,1)$. Put $f_\eta(y)\coloneqq\Pr(|y_i|\le h_i\text{ for all }i)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Under the hypotheses of Theorem~\ref{thm:main} with $n$ even,
\[
 \lim_{\eta\downarrow0}\mathfrak R(f_\eta)=2\zeta(d)c.
\]
\item Under the hypotheses of Theorem~\ref{thm:split},
\[
 \lim_{\eta\downarrow0}A_{f_\eta}=2\zeta(2)a,\qquad
 \lim_{\eta\downarrow0}C_{f_\eta}=2\zeta(2)b+2\zeta'(2)a.
\]
\end{enumerate}
\end{proposition}
\begin{proof}
This is Proposition~\ref{prop:getz} for a common family of weights.
Each factor of $f_\eta$ is a smooth tail probability evaluated at
$|y_i|$, constant near zero. Thus $0\le f_\eta\le1$, with support in
$C$ and value one on $(1-\eta)C$. The product law also satisfies the
averaging condition in part~\textup{(ii)} of that proposition. Solving
\eqref{eq:abres} for the two limits gives the stated identities.
\end{proof}

The proposition identifies $a$, $b$ and, for even $n$, $c$ with limits
of Getz's residues as the weights approach the indicator function of the
cube. The factor $2\zeta(d)$ accounts for the passage from primitive
representatives up to sign to integral vectors of all contents, and the
derivative of $\zeta$ accounts for the corresponding change in the
logarithm.

\subsection{Method of proof}
Heath-Brown's method starts from an identity that replaces the condition
that an integer vanish by a sum over reduced fractions with a smooth
kernel \cite[Theorem~1]{HB}. With a smooth weight the resulting integrals
decay rapidly in the Fourier frequencies. For the sharp cube they decay
only like the reciprocal of each frequency, and the slowly decaying part
contributes at order $B^{d-1}$ through the faces of the cube, so the
endpoints of the cube must be kept in the circle method.

In at least seven variables we apply Euler--Maclaurin summation on each
residue class in the coordinate directions, which, as in Schindler's
work, produces Bernoulli polynomials in the endpoint coefficients. The
terms of first order are integrals over single faces times complete
exponential sums. Quadratic cancellation in the complete sums makes these
terms absolutely summable over the denominators, and quadratic estimates
for integrals on faces of every codimension control the terms of higher
order.

In four to six variables quadratic cancellation no longer makes the face
terms summable over the denominators, so we detect the equation by an
exact smoothed divisor identity of Heath-Brown's type, normalized for
the closed cube, while keeping the height cutoff sharp. Since the closed
cubes of radii $B$ and $\lfloor B\rfloor+1/2$ contain the same lattice
points, we may evaluate a Fourier series away from every jump and retain
finitely many frequencies in each coordinate. Integration by parts in the
large frequencies then expresses their contribution through derivatives
on the faces and their intersections. On a nonsplit surface we also need
cancellation between denominators for the frequencies $m$ on the
reciprocal cone $m^tJ^{-1}m=0$, and when this cone contains a coordinate
axis we first sum the endpoint phases along that axis and then estimate
their variation.

On a split surface the height condition for two primitive vectors
$u,v\in\Z^2$ parametrizing a point implies $\norm{u}\norm{v}\ll_Q B$, so
at least one vector is short enough to sum over directly. The finite
parts of the two resulting logarithmic sums, together with the volume of
their overlap, give the second coefficient. Uniformity in the side
lengths is needed for the comparison with smooth counts, because
comparing two nested cubes at a fixed relative distance would leave an
uncertainty of order $B^2\log B$, whereas averaging the two-term formula
over nearby boxes preserves the coefficient of $B^2$.

To detect fluctuations, we consider the points for which a fixed
coordinate is strictly largest in absolute value. In this region the
height of a primitive representative is divisible by a prime $p$ exactly
when that coordinate vanishes modulo $p$, and a constant second
coefficient would force the proportion of heights divisible by $p$ to be
$1/p$. For $n\ge5$ we compute this proportion for each good prime with
the estimate of Vl\u{a}du\c{t}, Dymov, Kuksin and Maiocchi
\cite[Theorem~1.3]{VDKM}, which permits smooth tests supported at the
vertex of the cone, and the resulting weighted sum over the regions
differs from $1/p$ for every sufficiently large prime. On a nonsplit
surface we instead parametrize the points over the quadratic field of
the determinant, and in one region of positive volume the biases at
suitable primes multiply, which gives arbitrarily large ratios between
the proportion of heights divisible by a squarefree integer and its
reciprocal.

\subsection{Conventions and organization}
Implied constants may depend on $Q$ and the fixed choices made from it.
We write $e(t)\coloneqq\exp(2\pi\ii t)$ and use the Fourier kernel
$e(-x\cdot\xi)$, and we write $\zeta$ for the Riemann zeta function,
$\mu$ for the M\"obius function and $\one$ for the indicator function of
a condition.

Section~\ref{sec:split} treats solubility and split surfaces. After
establishing the real and arithmetic factors in
Section~\ref{sec:factors}, we prove Theorem~\ref{thm:main} for
$4\le n\le6$ in Section~\ref{sec:low} and for $n\ge7$ in
Section~\ref{sec:faces}. Section~\ref{sec:getz} identifies the residue
limits, and Sections~\ref{sec:sectors} and~\ref{sec:norm} contain the
proof of Theorem~\ref{thm:obstruction}.

\section{Solubility and split surfaces}\label{sec:split}
We give a finite test for solubility and compute both terms of the count
on a split quadric surface. The distinction between the two types of
soluble surfaces depends only on the square class of $\det J$.

\begin{lemma}\label{lem:test}
The form $Q$ is soluble if and only if it is indefinite over $\R$ and,
for each prime $p\mid 2\det J$, the congruence
\[
 Q(x)\equiv0\pmod{p^{2v_p(\det J)+1}}
\]
has a solution with at least one unit coordinate. For $n\ge5$,
indefiniteness alone suffices. A soluble form in four variables is the
orthogonal sum of two hyperbolic planes over $\Q$ if and only if
$\det J$ is a rational square.
\end{lemma}

\begin{proof}
By the Hasse--Minkowski theorem, a nondegenerate rational symmetric form
is isotropic over $\Q$ if and only if it is isotropic over $\R$ and over
every $\Q_p$. By Meyer's theorem, every indefinite rational form of rank
at least five is isotropic over $\Q$
\cite[Theorems~2.18 and~2.20, Corollary~2.19]{Jabuka}. We apply these
results to $J$, which has rank $n$ and the same isotropic vectors as $Q$.
Real isotropy is equivalent to indefiniteness.

At any prime $p$ we can scale a nonzero $p$-adic zero to have integral
coordinates, at least one of them a unit. Conversely, let $x$ be an
integral lift of a solution of the stated congruence. Since one coordinate
of $x$ is a unit, the identity $\adj(J)Jx=(\det J)x$ implies that for
some $i$ we have $s\coloneqq v_p((Jx)_i)\le v_p(\det J)$. Whenever
$p^k\mid Q(x)$ and $k>2s$, we have
\[
 Q(x+p^{k-s}t e_i)\equiv Q(x)+p^{k-s}t(Jx)_i\pmod{p^{k+1}},
\]
where $e_i$ is the $i$th coordinate vector. Indeed, the quadratic term
is divisible by $p^{2(k-s)}$, and $2(k-s)\ge k+1$. After division by
$p^k$ the coefficient of $t$ is a unit, so we can choose a digit $t$
to obtain a zero modulo $p^{k+1}$. The change in $(Jx)_i$ is divisible
by $p^{k-s}$ with $k-s>s$, so its valuation remains $s$. Starting at
$k=2v_p(\det J)+1$ and iterating, we obtain a $p$-adic zero with a unit
coordinate.

For $p\nmid 2\det J$ we can diagonalize $Q$ over $\F_p$ with all
coefficients nonzero. For the first three coefficients $a_1,a_2,a_3$,
the two sets of values
\[
 \{a_1u^2:u\in\F_p\},\qquad \{-a_3-a_2v^2:v\in\F_p\}
\]
intersect, since each has $(p+1)/2$ elements. We thus obtain a zero with
third coordinate one and all subsequent coordinates zero. Its gradient
is nonzero modulo $p$, so we can lift as before with $s=0$.

Finally, given a nonzero rational isotropic vector $v$, choose $w$ with
$v^tJw=1$. Replacing $w$ by $w-Q(w)v$ makes $w$ isotropic without
changing this pairing. The span of $v,w$ is then a hyperbolic plane with
Gram determinant $-1$. In dimension four we may write the restriction
of $Q$ to its orthogonal complement as $a_1s^2+a_2t^2$. The determinant
of $J$ has square class $-4a_1a_2$, or equivalently $-a_1a_2$. This
class is trivial precisely when the binary form is isotropic, in which
case the same construction gives a second hyperbolic plane.
\end{proof}

\subsection{The parametrization and the constants}
Under the hypotheses of Theorem~\ref{thm:split}, the two rulings
parametrize the points by pairs of rational lines in $\Q^2$. We vary
the four side lengths independently, since we shall average the resulting
formula over boxes in Section~\ref{sec:getz}. For $h\in[1/2,2]^4$ put
\[
 q_h(x)\coloneqq\max_{1\le i\le4}\frac{|x_i|}{h_i},
\]
and let $N_h(B)$ count points whose primitive integral representatives
satisfy $q_h(x)\le B$.

By matching hyperbolic bases and clearing denominators, we obtain an
integral matrix $T$ such that
\[
 D_0\coloneqq|\det T|>0,\qquad
 Q(Tz)=\lambda(z_1z_4-z_2z_3),\qquad \lambda\in\Q^\times.
\]
Alternatively, we may search for $T$ in order of increasing maximum
absolute entry. Write the entries of a two-by-two matrix in row order.
Each projective matrix of rank one determines its column and row lines
uniquely. Choosing a primitive integral vector on each line, we obtain
exactly four signed pairs $(u,v)$ representing a given point
$[T(u\otimes v)]$.

The tensor $u\otimes v$ is primitive, since its reduction is nonzero at
every prime. Hence the content of $T(u\otimes v)$ divides $D_0$, by the
identity $\adj(T)T=(\det T)\mathrm{Id}$. We can therefore determine the
content from the residue classes of the two factors. Put
\[
 \mathcal R\coloneqq\{r\in(\Z/D_0\Z)^2:\gcd(r_1,r_2,D_0)=1\},\qquad
 \rho\coloneqq D_0^{-2}\prod_{p\nmid D_0}(1-p^{-2}),
\]
and write $\mathcal P_j$ for the primitive vectors in $\Z^2$ of class
$j\in\mathcal R$. For $u\in\mathcal P_r$ and $v\in\mathcal P_s$ the
content and the height condition are respectively
\[
 g\coloneqq\gcd(D_0,\text{entries of }T(r\otimes s)),\qquad
 q_h(T(u\otimes v))\le gB.
\]

Fix $r,s\in\mathcal R$. Write $S_2\coloneqq\partial[-1,1]^2$ and use
ordinary length on each side, with product measure on $S_2^2$. For
$u=t\theta$ and $v=t'\phi$, where $\theta,\phi\in S_2$ and $t,t'>0$,
the height condition takes the form $tt'\le B\sqrt{W(\theta,\phi)}$,
where
\[
 W(\theta,\phi)\coloneqq\frac{g^2}{q_h(T(\theta\otimes\phi))^2}.
\]
We shall use the angular integrals
\begin{align*}
 U(\theta)&\coloneqq\tfrac12\int_{S_2}W(\theta,\phi)\dd\phi,
 & V(\phi)&\coloneqq\tfrac12\int_{S_2}W(\theta,\phi)\dd\theta,\\
 I'&\coloneqq\int_{S_2^2}W,
 & L'&\coloneqq\int_{S_2^2}W\log W.
\end{align*}
Since $\norm{\theta\otimes\phi}=1$ and $T$ is invertible, compactness
gives a uniform lower bound $q_h(T(\theta\otimes\phi))\ge m_0>0$.
Consequently $W,U,V$ are uniformly bounded and Lipschitz in their angular
variables and depend continuously on $h$.

The planar density of each primitive residue class is $\rho$. For either
weight $F=U,V$, the integral of $F$ over $S_2$ is $I'/2$, so we put
$\alpha_{\mathrm{pl}}\coloneqq\rho I'/4$. For $(j,F)=(r,U)$ or $(s,V)$ define
\begin{equation}\label{eq:finitepart}
 \begin{aligned}
 A_{j,F}(t)&\coloneqq\sum_{\substack{w\in\mathcal P_j\\\norm{w}\le t}}
                  F(w/\norm{w}),\\
 k_{j,F}&\coloneqq\alpha_{\mathrm{pl}}+2\int_1^\infty
             (A_{j,F}(t)-\alpha_{\mathrm{pl}} t^2)t^{-3}\dd t.
 \end{aligned}
\end{equation}
In the sum with the additional weight $\norm{w}^{-2}$, the leading
term grows logarithmically. We shall see that $k_{j,F}$ is its finite
part.

\begin{proposition}\label{prop:split}
Uniformly for $h\in[1/2,2]^4$ and real $B\ge2$, the asymptotic
\eqref{eq:split} holds for $N_h(B)$ with continuous coefficients
\begin{equation}\label{eq:ab}
 \begin{aligned}
 a(h)&=\frac{\rho^2}{8}\sum_{r,s\in\mathcal R} I',\\
 b(h)&=\frac14\sum_{r,s\in\mathcal R}
 \left(\rho(k_{r,U}+k_{s,V})+\frac{\rho^2}{4}(L'-I')\right).
 \end{aligned}
\end{equation}
The integrals in \eqref{eq:finitepart} converge absolutely, and $a(h)>0$.
\end{proposition}

\begin{proof}
We first establish the two planar estimates used to count the factors.
For a closed convex polygon $E\subset[-R_{\mathrm{pl}},R_{\mathrm{pl}}]^2$ with a bounded number of
sides and $R_{\mathrm{pl}}\ge1$, we have
\begin{equation}\label{eq:planar}
 \begin{aligned}
 \#(E\cap\mathcal P_j)&=\rho\vol_2(E)+O_Q(R_{\mathrm{pl}}\log(2R_{\mathrm{pl}})),\\
 A_{j,F}(R_{\mathrm{pl}})&=\alpha_{\mathrm{pl}} R_{\mathrm{pl}}^2+O_Q(R_{\mathrm{pl}}\log(2R_{\mathrm{pl}})).
 \end{aligned}
\end{equation}
Before imposing primitivity, tile the plane by squares of side $D_0$
centered at the points of the residue class. For a polygon in $[-Y,Y]^2$,
the cells meeting its boundary lie within a fixed distance of segments of
total length $O(Y)$. There are $O_Q(Y+1)$ such cells. The number of
nonzero points of the class in the closed polygon thus differs from its
area divided by $D_0^2$ by $O_Q(Y+1)$, including points on the boundary.

For the weighted count in $[-Y,Y]^2$, the boundary cells and those with
centers $z$ satisfying $\norm{z}\le2D_0$ contribute at most $O_Q(Y+1)$
to the error. On every other cell the variation of the angular weight is
$O_Q(1/\norm{z})$, since for $x$ in the cell
\[
 \norm{\frac{x}{\norm{x}}-\frac{z}{\norm{z}}}
 \le\frac{2\norm{x-z}}{\norm{z}}.
\]
There are at most $8t$ integral centers of norm $t$ for each positive
integer $t$, so the total error is again $O_Q(Y+1)$. On each side of
$S_2$ the area element in the coordinates $x=t\theta$ is
$t\dd t\dd\theta$. The weighted area of the square is therefore
$Y^2\int_{S_2}F/2$.

For a nonzero vector $w$ we impose primitivity by inserting
$\sum_{k\mid w_1,\ k\mid w_2}\mu(k)$. Only $k\le R_{\mathrm{pl}}$ with $(k,D_0)=1$
can occur, since $j\in\mathcal R$. The vector $w/k$ has class $k^{-1}j$
and the same direction as $w$. Summing the cell errors with $Y=R_{\mathrm{pl}}/k$
gives $O_Q(R_{\mathrm{pl}}\log(2R_{\mathrm{pl}}))$, while the area multiplier is
\[
 D_0^{-2}\sum_{\substack{k\le R_{\mathrm{pl}}\\(k,D_0)=1}}\frac{\mu(k)}{k^2}
 =\rho+O_Q(R_{\mathrm{pl}}^{-1}).
\]
This proves \eqref{eq:planar}, since $\int_{S_2}F=I'/2$.

To evaluate the sum with the additional radial weight, write
$\norm{w}^{-2}=R_{\mathrm{pl}}^{-2}+2\int_{\norm{w}}^{R_{\mathrm{pl}}} t^{-3}\dd t$. Summing over
$w$ gives $R_{\mathrm{pl}}^{-2}A_{j,F}(R_{\mathrm{pl}})+2\int_1^{R_{\mathrm{pl}}} A_{j,F}(t)t^{-3}\dd t$, including
the vectors of norm one. Substituting \eqref{eq:planar} yields
\begin{equation}\label{eq:short}
 \sum_{\substack{w\in\mathcal P_j\\\norm{w}\le R_{\mathrm{pl}}}}
 \frac{F(w/\norm{w})}{\norm{w}^2}
 =2\alpha_{\mathrm{pl}}\log R_{\mathrm{pl}}+k_{j,F}+O_Q(R_{\mathrm{pl}}^{-1}\log(2R_{\mathrm{pl}})).
\end{equation}
Indeed, the integral of the absolute error in \eqref{eq:finitepart} over
$[R_{\mathrm{pl}},\infty)$ is $O_Q(R_{\mathrm{pl}}^{-1}\log(2R_{\mathrm{pl}}))$. After subtraction of
$2\alpha_{\mathrm{pl}}\log R_{\mathrm{pl}}$, the finite sums in \eqref{eq:short} thus converge
uniformly in $h$ to $k_{j,F}$, which is consequently continuous.

We now count pairs by separating the two ranges in which one factor is
short. Choose $K_0\ge1$ with $K_0^2\ge D_0/m_0$ and put $R_{\mathrm{pl}}=K_0\sqrt B$.
Every admissible pair satisfies
$\norm{u}\norm{v}\le D_0B/m_0\le R_{\mathrm{pl}}^2$, so at least one factor has norm
at most $R_{\mathrm{pl}}$. For fixed $u=t\theta$ with $t\le R_{\mathrm{pl}}$, the four absolute
linear inequalities on $v$ define a polygon in the square of radius
$D_0B/(m_0t)$. Its radial limit in direction $\phi$ is
$B\sqrt{W(\theta,\phi)}/t$, so its area is $(B/t)^2U(\theta)$. For
large $B$ the error in \eqref{eq:planar}, summed over these $u$, is
\[
 \ll_Q\sum_{1\le t\le R_{\mathrm{pl}}}8t\,\frac Bt\log(2B)
 \ll_Q BR_{\mathrm{pl}}\log(2B).
\]
By \eqref{eq:short} the number of pairs with $\norm{u}\le R_{\mathrm{pl}}$ is
\[
 \rho B^2(2\alpha_{\mathrm{pl}}\log R_{\mathrm{pl}}+k_{r,U})+O_Q(B^{3/2}\log(2B)).
\]
For fixed $v$, the corresponding area is
$(B/\norm{v})^2V(v/\norm{v})$. Thus the count with $\norm{v}\le R_{\mathrm{pl}}$ has
the same expression with $k_{s,V}$ in place of $k_{r,U}$.

To subtract the overlap, let $E_B$ be the real region defined by both
norm bounds and the height inequality. Each section in either factor is a
polygon with at most twelve sides in the square of radius $R_{\mathrm{pl}}$. Applying
\eqref{eq:planar} in $v$ for each of $O(R_{\mathrm{pl}}^2)$ choices of $u$ gives a
total error $O_Q(R_{\mathrm{pl}}^3\log(2R_{\mathrm{pl}}))$. In the sum of the section areas we may
interchange the finite sum over $u$ and the integral over $v$. Applying
\eqref{eq:planar} in $u$ under this integral gives the same error, since
the square of integration has area $4R_{\mathrm{pl}}^2$. The overlap count is therefore
$\rho^2\vol_4(E_B)+O_Q(R_{\mathrm{pl}}^3\log(2R_{\mathrm{pl}}))$.

Scaling both factors by $\sqrt B$ extracts a factor $B^2$ from the
volume. For fixed directions the remaining radial integral is
\[
 \int_0^{K_0}\frac t2\min(K_0^2,W/t^2)\dd t
 =\frac W4+W\log K_0-\frac W4\log W,
\]
where we split at $\sqrt W/K_0\le K_0$. Integrating over the directions
gives $\vol_4(E_B)=B^2(I'/4+I'\log K_0-L'/4)$. Since
\[
 4\rho\alpha_{\mathrm{pl}}\log R_{\mathrm{pl}}=\rho^2 I'\bigl(\tfrac12\log B+\log K_0\bigr),
\]
the terms in $\log K_0$ cancel when we subtract the overlap. Summing
over residue pairs and dividing by the four choices of signs proves
\eqref{eq:ab}. We may include bounded $B\ge2$ by increasing the error
constant. The coefficients are continuous by the continuity of the
angular integrals and of $k_{j,F}$, and $a(h)>0$ since $W>0$.

The two coefficients are independent of $T$. Indeed, $a(h)$ is the
limit of $N_h(B)/(B^2\log B)$, and $b(h)$ is the limit of
$N_h(B)/B^2-a(h)\log B$. Taking $h=(1,1,1,1)$ proves the box formula
in Theorem~\ref{thm:split}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:determinant}]
Take $T=\mathrm{Id}$ and $h=(1,1,1,1)$ in Proposition~\ref{prop:split}.
Since $D_0=1$, there is just one residue class, of density
$\rho=1/\zeta(2)$. The identity $\norm{\theta\otimes\phi}=1$ gives
$W=1$ on $S_2^2$. The perimeter of $S_2$ is $8$, so
$I'=64$, $L'=0$, $U=V=4$ and $2\alpha_{\mathrm{pl}}=32\rho$.

There are $8\varphi(j)$ primitive vectors of maximum norm $j$ in
$\Z^2$, where $\varphi$ is Euler's totient. For $j>1$ each of the four
sides of the square contains $2\varphi(j)$ such vectors and none of
the corners is primitive. For $j=1$ all eight boundary vectors are
primitive. Thus by \eqref{eq:short} both finite parts in \eqref{eq:ab} equal
\[
 32\lim_{R_{\mathrm{pl}}\to\infty}\left(\sum_{j\le R_{\mathrm{pl}}}\frac{\varphi(j)}{j^2}
                  -\rho\log R_{\mathrm{pl}}\right).
\]
Expanding $\varphi(j)/j=\sum_{k\mid j}\mu(k)/k$, we obtain
\[
 \sum_{j\le R_{\mathrm{pl}}}\frac{\varphi(j)}{j^2}
 =\sum_{k\le R_{\mathrm{pl}}}\frac{\mu(k)}{k^2}\sum_{l\le R_{\mathrm{pl}}/k}\frac1l
 =\rho(\log R_{\mathrm{pl}}+\gamma_{\rm E})-\frac{\zeta'(2)}{\zeta(2)^2}+o(1).
\]
Here the inner sum is $\log(R_{\mathrm{pl}}/k)+\gamma_{\rm E}+O(k/R_{\mathrm{pl}})$. The total
error from this approximation is $O(R_{\mathrm{pl}}^{-1}\log(2R_{\mathrm{pl}}))$. The tails of the
two main sums satisfy the same bound by the integral test. Differentiating
$1/\zeta(s)=\sum_{k\ge1}\mu(k)k^{-s}$ at $2$ gives the derivative term.
Substitution in \eqref{eq:ab} gives $a=8\rho^2$ and
\[
 b=16\rho^2\left(\gamma_{\rm E}-\frac{\zeta'(2)}{\zeta(2)}\right)-4\rho^2,
\]
as claimed.
\end{proof}

\section{The real integral and the complete sums}\label{sec:factors}
We establish convergence and positivity of the two factors in the leading
coefficient of Theorem~\ref{thm:main}. Throughout this section we assume
the hypotheses of that theorem. For a function $f$ on $(\Z/q\Z)^n$ put
\begin{equation}\label{eq:A}
 A_q[f]\coloneqq q^{-n}\sum_{b\bmod q}^{*}\sum_{z\bmod q}e(bQ(z)/q)f(z),
 \qquad A_q(m)\coloneqq A_q[z\mapsto e(m\cdot z/q)]\quad(m\in\Z^n).
\end{equation}
The star restricts the sum to units. At $q=1$ each sum has one term.
We define the singular integral, the singular series and the leading
coefficient by
\begin{equation}\label{eq:constant}
 I\coloneqq\int_{\R}\left(\int_C e(tQ(x))\dd x\right)\dd t,
 \qquad S\coloneqq\sum_{q\ge1} A_q(0),\qquad c\coloneqq\frac{IS}{2\zeta(d)}.
\end{equation}
We sum in order of increasing $q$. This convention matters in dimension
four, where we shall use cancellation between denominators.

The factors $I$ and $S$ correspond to integral zeros of all contents.
Let $R_Q(Y)$ count all integral zeros in $YC$, including the origin.
Removing the origin and imposing primitivity gives
\begin{equation}\label{eq:mobius}
 2N(B)=\sum_{a\le B}\mu(a)(R_Q(B/a)-1),\qquad
 \sum_{a\ge1}\frac{\mu(a)}{a^d}=\frac1{\zeta(d)}.
\end{equation}
Indeed, a nonzero vector of content $k$ enters the first sum with
multiplicity $\sum_{a\mid k}\mu(a)=\one_{k=1}$, and each projective point
has two primitive representatives. The second equality follows by
absolute multiplication of Dirichlet series, since $d\ge2$.

\subsection{Oscillatory integrals over boxes}
We need decay estimates that are uniform in a linear perturbation of the
phase and that remain valid on the faces of the box.

\begin{lemma}\label{lem:osc}
Let $P$ be a fixed real quadratic polynomial on $\R^j$, $j\le n$, whose
quadratic part has rank $r$. Let $\Psi$ be smooth on a fixed neighborhood
of $[-1,1]^j$, with uniformly bounded derivatives through a sufficiently
large fixed order. Then, uniformly in $\xi\in\R^j$,
\begin{equation}\label{eq:osc}
 \left|\int_{[-1,1]^j}\Psi(x)e(tP(x)+\xi\cdot x)\dd x\right|
 \ll (1+|t|)^{-r/2}\log^n(2+|t|).
\end{equation}
In particular, the outer integral defining $I$ converges absolutely, and
$I>0$.
\end{lemma}

\begin{proof}
First consider the integral over $\R^j$ with a smooth amplitude supported
in a fixed compact set. For $|t|\ge1$ we claim a bound $O(|t|^{-r/2})$
uniform in the linear term. After an orthogonal change of variables the
quadratic part is $\sum_{i=1}^r\vartheta_i y_i^2$ with each $\vartheta_i\ne0$.
Fourier invert the amplitude in these $r$ variables. By repeated
integration by parts, the partial Fourier transform has bounded $L^1$
norm in the frequency variables, uniformly in the remaining coordinates.
To justify integration in $y$ first, insert the factor
$\exp(-\pi\delta\sum_{i=1}^r y_i^2)$ with $\delta>0$. For each real
$\eta$ and each $\vartheta\ne0$, completing the square in the Gaussian
integral gives
\[
 \left|\int_{\R}\exp(-\pi\delta y^2)e(t\vartheta y^2+\eta y)\dd y\right|
 \le |\delta-2\ii t\vartheta|^{-1/2}.
\]
Multiplying these bounds and integrating against the partial Fourier
transform gives the claim on letting $\delta\downarrow0$. The remaining
coordinates range over the projection of the fixed support.

For the box integral, smooth each interval indicator by convolution with
a fixed smooth compactly supported probability density rescaled to width
$\delta_0\coloneqq c_0(2+|t|)^{-n-2}$. Choose $c_0>0$ small enough that
the enlarged box lies in the given neighborhood. The product of the
smoothed indicators differs from the box indicator by $O(\delta_0)$ in
$L^1$, since they differ only within distance $O(\delta_0)$ of the
boundary. The Fourier transform of each smoothed indicator has $L^1$
norm $O(\log(2+|t|))$. In fact, the interval transform is bounded by
$\min(2,1/(\pi|\eta|))$, and the transform of the rescaled density
decays rapidly for $|\eta|>\delta_0^{-1}$ in the variable $\delta_0\eta$.
Multiply $\Psi$ by a fixed smooth cutoff equal to one on all the enlarged
boxes. Fourier inversion of the smoothed indicators now expresses the
integral as a superposition of integrals with this fixed cutoff and
varying linear terms. The compact support estimate gives
\eqref{eq:osc}, since $j\le n$ and the smoothing error is
$O((2+|t|)^{-n-2})$. For $|t|\le1$ the bound follows directly by
integration of $|\Psi|$.

On a face with $s$ fixed coordinates the matrix of the quadratic part
of the restricted form is obtained by deleting $s$ rows and $s$ columns
from $J$, up to the factor $1/2$. Its rank is at least $n-2s$, so we may
use this lower bound in \eqref{eq:osc} whenever it is positive.

For $P=Q$ and $\Psi=1$ we have $r=n\ge4$, so the transform in
\eqref{eq:constant} is integrable. By Fourier inversion, the image of
Lebesgue measure on $C$ under $Q$ has a continuous density whose value
at zero is $I$. Scale a nonzero real zero $x$ into the interior of $C$.
Since $Jx\ne0$, we may replace one coordinate by $Q$ in a neighborhood
of $x$. On a smaller neighborhood the absolute Jacobian is bounded above
and away from zero, and the image contains the product of an interval
about zero with a box of positive $(n-1)$-dimensional volume in the other
coordinates. The density is therefore bounded below by a positive
constant on that interval.
\end{proof}

\subsection{Complete sums and cancellation in the modulus}
We estimate the sums $A_q(m)$ by separating the primes at which $2J$ is
invertible from the finitely many others. Write $q=bl$, with $b$ supported on bad primes and
$l$ coprime to them. Put $D(m)\coloneqq m^t\adj(J)m$, and write $\tau$
for the divisor function and $\varphi$ for Euler's totient. The equation
$D(m)=0$ defines the reciprocal cone, since $\adj(J)=(\det J)J^{-1}$.
In four variables we need cancellation in the sum over $l$ precisely
for frequencies on this cone.

\begin{lemma}\label{lem:arithmetic}
For $(a,q)=1$ and $m\in\Z^n$ we have
\begin{equation}\label{eq:complete}
 \left|\sum_{z\bmod q}e((aQ(z)+m\cdot z)/q)\right|\ll_Q q^{n/2},
 \qquad |A_q(m)|\ll_Q q^{1-n/2}.
\end{equation}
Uniformly for $T_1\ge1$,
\begin{equation}\label{eq:dyadic}
 \sum_{T_1\le q<2T_1}|A_q(m)|\ll_Q
 \begin{cases}
 T_1^{-1}\log(2T_1),&n=5,\\
 T_1^{-1}\tau(|D(m)|)(1+\log(2T_1))^{O_Q(1)},&n=4,\ D(m)\ne0.
 \end{cases}
\end{equation}
If $n=4$ and $D(m)=0$, then
\begin{equation}\label{eq:cone}
 A_q(m)=A_b(m)\chi(l)\varphi(l)/l^2,
 \qquad |A_b(m)|\ll_Q b^{-1},
\end{equation}
where $\chi$ is the quadratic character of $\det J$, set to zero at all
bad primes. For $T_2\ge1$ the sum of $\chi(l)\varphi(l)/l^2$ over any
interval in $[T_2,2T_2]$ is $O_Q(\log(2T_2)/T_2)$.

In every case, for $T_1\ge1$ and $\eps>0$,
\[
 \sum_{q>T_1}A_q(0)\ll_{Q,\eps}T_1^{-1+\eps},
\]
with absolute convergence for $n\ge5$.
\end{lemma}

\begin{proof}
For a unit $u$ modulo $q$, changing $z$ to $u^{-1}z$ and reindexing the
unit coefficient of $Q$ gives $A_q(um)=A_q(m)$. In the Chinese remainder
decomposition for coprime moduli, the linear frequencies on the two
factors are unit multiples of $m$. Thus $A_q(m)$ is multiplicative in
$q$ for fixed $m$.

To prove \eqref{eq:complete}, expand the absolute square of the complete
sum, writing the two vectors as $z+h$ and $z$. The difference of the
quadratic values is $Q(h)+z^tJh$. By orthogonality the sum in $z$ vanishes
unless $Jh\equiv0\pmod q$, in which case it has modulus $q^n$. Every such
$h$ satisfies $(\det J)h\equiv0\pmod q$, so there are at most
$\gcd(q,\det J)^n\le|\det J|^n$ choices of $h$. Taking square roots gives
the first bound, and summing over the units and dividing by $q^n$ gives
the second.

We next evaluate the complete sum at a good prime power $p^k$. Write
$e_q(y)\coloneqq e(y/q)$, interpreting fractions in the argument modulo
$q$ when their denominators are units. Completing the square by translating
by $a^{-1}J^{-1}m$ gives the constant phase
\[
 e_{p^k}\left(-\frac{a^{-1}D(m)}{2\det J}\right).
\]
Over $\Z/p^k\Z$ we may diagonalize $Q$ with unit coefficients
$u_1,\ldots,u_n$. Indeed, if every value vanished modulo $p$, polarization
would give $J\equiv0\pmod p$. A vector of unit value spans a nonsingular
summand, and we can repeat the argument on its unimodular orthogonal
complement. The complete sum is thus the displayed phase times
$\prod_{i=1}^n G_k(au_i)$, where for a unit $u$ we put
\[
 G_k(u)\coloneqq\sum_{v\bmod p^k}e_{p^k}(uv^2),\qquad G_0(u)\coloneqq1.
\]
For $k\ge2$, writing $v=w+p^{k-1}t$ and summing first over $t\bmod p$
gives zero unless $p\mid w$. Writing $w=pw'$ in the remaining terms
gives $G_k(u)=pG_{k-2}(u)$. At $k=1$, counting square roots yields
\[
 G_1(u)=\sum_{y\bmod p}\left(\frac yp\right)e_p(uy)
       =\left(\frac up\right)G_1(1),
\]
where $(\frac{\cdot}{p})$ denotes the Legendre symbol. Applying the
invertible change $(v,w)\mapsto(v-w,v+w)$ to the absolute square gives
$|G_1(1)|^2=p$. Also $\overline{G_1(1)}=(\frac{-1}{p})G_1(1)$, so
$G_1(1)^2=(\frac{-1}{p})p$.

In four variables the product $u_1\cdots u_4$ has the square class of
$\det J$, since $2^4$ is a square. The preceding formulas give
$\prod_iG_k(au_i)=p^{2k}\chi(p)^k$, independently of $a$. After inversion
of $a$ in the phase, multiplication by $-1/(2\det J)$ also permutes the
units. Thus, by multiplicativity,
\[
 A_l(m)=l^{-2}\chi(l)c_l(D(m)),\qquad
 c_l(y)\coloneqq\sum_{a\bmod l}^{*}e_l(ay).
\]
Subtracting the nonunits from the full sum at $p^k$ gives
\[
 c_{p^k}(y)=p^k\one_{p^k\mid y}-p^{k-1}\one_{p^{k-1}\mid y}.
\]
Hence $|c_l(y)|\le(l,y)$ and $c_l(0)=\varphi(l)$, which proves
\eqref{eq:cone} in view of \eqref{eq:complete}.

For $y=D(m)\ne0$, summing over common divisors gives
\[
 \sum_{l\le T_2}(l,y)\le\sum_{j\mid |y|}j\left\lfloor\frac{T_2}{j}\right\rfloor
 \le T_2\tau(|y|).
\]
Consequently, for each fixed bad part $b<2T_1$,
\[
 \sum_{T_1\le bl<2T_1}|A_{bl}(m)|
 \ll_Q \frac1b\left(\frac{b}{T_1}\right)^2
       \sum_{l\le 2T_1/b}(l,y)
 \ll_Q \frac{\tau(|y|)}{T_1},
\]
where $l$ runs over good parts on the left. There are at most
$(1+\log(2T_1))^{O_Q(1)}$ choices of $b$, since the exponent of each of the finitely
many bad primes is $O(\log(2T_1))$. This proves the four-variable bound
in \eqref{eq:dyadic}.

In five variables the product of Gauss sums has modulus $p^{5k/2}$.
For odd $k$ its dependence on $a$ is through $(\frac ap)$, which is
unchanged on replacing $a$ by its inverse. The remaining unit sum thus
has the form
\[
 \sum_{a\bmod p^k}^{*}\left(\frac ap\right)e_{p^k}(ay),
 \qquad y\equiv-\frac{D(m)}{2\det J}\pmod{p^k}.
\]
Summing over the lifts of each unit modulo $p$ gives zero unless
$p^{k-1}\mid y$. When this divisibility holds, we obtain $p^{k-1}$ times a character sum
modulo $p$ of modulus at most $\sqrt p$, by the formula for $G_1$ when
$p^k\nmid y$ and by character orthogonality when $p^k\mid y$. For even
$k$ we use the bound $p^k$ for the unit sum. Including the normalization
$p^{-5k}$, we find that for $l=s^2t$ with $t$ squarefree,
$|A_l(m)|\le l^{-3/2}t^{-1/2}$. For $b<2T_1$ this gives
\[
 \sum_{T_1/b\le l<2T_1/b}|A_l(m)|
 \ll (T_1/b)^{-3/2}\sum_{s\le\sqrt{2T_1/b}}
                 \sum_{t\le 2T_1/(bs^2)}t^{-1/2}
 \ll (T_1/b)^{-1}\log(2T_1),
\]
where the sum on the left is over good parts. The final estimate follows
by summing $1/s$. By \eqref{eq:complete}, $|A_b(m)|\ll_Q b^{-3/2}$,
and $\sum_b b^{-1/2}$ converges over integers supported on the finite set
of bad primes. This proves the remaining bound in \eqref{eq:dyadic}.

It remains to estimate the sum on $D(m)=0$ in four variables. Here
$\det J$ is nonsquare by hypothesis. By quadratic reciprocity, $\chi$ is
periodic and nonprincipal. To see nonprincipality, first remove square
factors from $\det J$. If the resulting integer has an odd prime factor,
choose a nonsquare residue at one such prime and the residue $1$ at the
other odd bad primes and modulo $8$. By reciprocity the character is
$-1$ on this class. The remaining nontrivial square classes $-1,2,-2$
give nonprincipal characters modulo $8$, and we may again prescribe the
residue $1$ at the odd bad primes.

Interval sums of $\chi$ are therefore bounded by its period. Expanding
$\varphi(l)/l=\sum_{j\mid l}\mu(j)/j$, we obtain for $1\le X\le2T_2$
\[
 \sum_{l\le X}\chi(l)\frac{\varphi(l)}l
 =\sum_{j\le X}\frac{\mu(j)\chi(j)}j\sum_{k\le X/j}\chi(k)
 \ll_Q\log(2T_2).
\]
Partial summation with $1/l$ gives the asserted bound on every interval
in $[T_2,2T_2]$. For $b\le T_1$ apply this bound with $T_2=T_1/b$ in
\eqref{eq:cone}. After multiplication by $A_b(m)$ the contribution of
each $b$ to any subinterval of $[T_1,2T_1]$ is $O_Q(\log(2T_1)/T_1)$. For
$T_1<b\le2T_1$ the same bound follows directly, since only $l=1$ is
possible. Summing over $b$ and then over dyadic intervals gives the
claimed tail bound at $m=0$. For $n=5$ we sum \eqref{eq:dyadic}
absolutely, and for $n\ge6$ we use \eqref{eq:complete} directly.
\end{proof}

\subsection{Local densities and positivity}
We identify each prime-power series with a density of congruence
solutions. In dimension four we also need to relate the sum in increasing
order of the modulus to a quotient of Dirichlet $\mathrm{L}$-values.

\begin{lemma}\label{lem:positive}
The series $S$ is positive. For each prime $p$ the local factor is
\begin{equation}\label{eq:local}
 \sigma_p(Q)\coloneqq\sum_{j\ge0}A_{p^j}(0)
 =\lim_{k\to\infty}p^{-k(n-1)}\#\{x\bmod p^k:Q(x)\equiv0\pmod{p^k}\}.
\end{equation}
For $n\ge5$, $S=\prod_p\sigma_p(Q)$.
\end{lemma}

\begin{proof}
By additive orthogonality, the normalized count at level $k$ is
\[
 p^{-kn}\sum_{a\bmod p^k}\sum_{x\bmod p^k}e_{p^k}(aQ(x))
 =\sum_{j=0}^k A_{p^j}(0).
\]
Indeed, for a character of reduced denominator $p^j$ each vector modulo
$p^j$ has $p^{(k-j)n}$ lifts, and the trivial character corresponds to
$j=0$. The series converges by \eqref{eq:complete}, proving
\eqref{eq:local}.

Each local factor is strictly positive. At a fixed nonzero integral zero
choose a partial derivative of finite $p$-adic valuation $v$, which is
possible since $J$ is nonsingular. Vary the other $n-1$ coordinates
within their classes modulo $p^{2v+1}$. The original value of the chosen
coordinate still gives a zero modulo $p^{2v+1}$, with derivative of
valuation $v$. By the lifting argument of Lemma~\ref{lem:test}, each
choice of the other coordinates lifts in the chosen coordinate to a
solution modulo $p^k$ for $k\ge2v+1$. Thus the normalized count is at
least $p^{-(2v+1)(n-1)}$. For $n\ge5$, absolute convergence and
multiplicativity give $S=\prod_p\sigma_p(Q)$, and the product is positive
since $\sum_p|\sigma_p(Q)-1|<\infty$.

For $n=4$ we first sum over the good parts of the moduli. The identity
\[
 \frac{\chi(l)\varphi(l)}{l^2}
 =\sum_{jk=l}\frac{\mu(j)\chi(j)}{j^2}\frac{\chi(k)}k
\]
expresses the summand as a Dirichlet convolution. Write
$\mathrm{L}(s,\chi)\coloneqq\sum_{k\ge1}\chi(k)k^{-s}$ for $\Re s>0$. The series
of $\chi(k)/k$ converges by bounded character sums, so its partial sums
are uniformly bounded. Since the series in $j$ converges absolutely,
dominated convergence gives
\[
 \lim_{X\to\infty}\sum_{l\le X}\frac{\chi(l)\varphi(l)}{l^2}
 =\mathrm{L}(1,\chi)\sum_{j\ge1}\frac{\mu(j)\chi(j)}{j^2}
 =\frac{\mathrm{L}(1,\chi)}{\mathrm{L}(2,\chi)}.
\]
The terms with bad prime divisors vanish on the left. By
\eqref{eq:complete}, $\sum_b|A_b(0)|<\infty$ on the bad support. Applying
dominated convergence once more, now with the inner cutoff $l\le X/b$
in \eqref{eq:cone}, we obtain in the prescribed order
\[
 S=\frac{\mathrm{L}(1,\chi)}{\mathrm{L}(2,\chi)}\prod_{p\mid2\det J}\sigma_p(Q).
\]

For real $s>1$ the Euler product gives $\mathrm{L}(s,\chi)>0$. It remains to
exclude a zero at $s=1$. If $\mathrm{L}(1,\chi)=0$, then
$\zeta(s)\mathrm{L}(s,\chi)$ is holomorphic on $\Re s>0$. Indeed, partial
summation gives holomorphy of $\mathrm{L}$ there, and subtracting the integral
of $x^{-s}$ from the zeta series leaves only a simple pole at $1$ for
$\zeta$. The Dirichlet coefficients of the product are
$a_j\coloneqq\sum_{k\mid j}\chi(k)$. They are nonnegative and are at
least one on squares, as follows by multiplying the prime-power sums
$1+\chi(p)+\cdots+\chi(p)^\nu$.

Under the assumed holomorphy the Taylor series about $2$ converges at
$1/2$. Differentiating the Dirichlet series termwise at $2$ and
interchanging the resulting nonnegative sums would therefore give
\[
 \zeta(1/2)\mathrm{L}(1/2,\chi)
 =\sum_{j\ge1}\frac{a_j}{j^2}\sum_{k\ge0}
       \frac{((3/2)\log j)^k}{k!}
 =\sum_{j\ge1}\frac{a_j}{\sqrt j}<\infty.
\]
The terms with $j$ a square already dominate the harmonic series. Hence
$\mathrm{L}(1,\chi)\ne0$, and continuity from the right gives $\mathrm{L}(1,\chi)>0$.
Together with the positive local factors this proves $S>0$.
\end{proof}

\section{The correction in four to six variables}\label{sec:low}
We compute $P_Q(B)$ under the hypotheses of Theorem~\ref{thm:main}
with $4\le n\le6$. The closed cubes of radii $Y$ and $\lfloor Y\rfloor+1/2$
contain exactly the same lattice points. At the latter radius we can
evaluate a Fourier series for the count away from every jump. In each
coordinate we retain a finite set of frequencies and express the
contribution of the higher frequencies, to the required precision, in
terms of derivatives at the two endpoints.

Let $w$ be the positive multiple of
$\exp(-1/((t-1/2)(3/2-t)))$ on $(1/2,3/2)$ with integral one, extended
by zero elsewhere. Define
\begin{equation}\label{eq:kernel}
\begin{aligned}
 \mathfrak h(r,y)&\coloneqq\sum_{j\ge1}\frac{w(rj)-w(|y|/(rj))}{rj},\qquad r>0,\\
 \kappa_X&\coloneqq\frac{X}{\sum_{j\ge1}w(j/X)},\qquad
 K\coloneqq5+4\sum_\nu |[x^\nu]Q|,
\end{aligned}
\end{equation}
where $[x^\nu]Q$ is the coefficient of $x^\nu$ in $Q$. We take
$X\in\Z+1/2$ with $X\ge3/2$. The denominator in $\kappa_X$ is positive
because a nearest integer to $X$ lies at distance $1/2<X/2$ from $X$.
For $R\ge1/K$ and $m\in\Z^n$ put
\begin{equation}\label{eq:mode}
 g_R(x)\coloneqq \mathfrak h(1/R,Q(x)),\qquad
 I_m(R)\coloneqq\int_C g_R(x)e(-Rm\cdot x)\dd x.
\end{equation}
In particular, $I_0(R)$ is the integral of $g_R$ over the box.

\subsection{A formula using endpoint derivatives}
We use the same frequency cutoff and differentiation order for every
content in \eqref{eq:mobius}. In terms of the original height bound $B$,
these are
\begin{equation}\label{eq:orders}
 H_0\coloneqq\max(2,\lfloor B^{1/20}\rfloor),\qquad
 \ell\coloneqq\begin{cases}22&n=4,\\2&n=5,6.\end{cases}
\end{equation}
For $q\le KX$ write $R=X/q$ and fix a residue vector $z$ modulo $q$.
The endpoint coefficients involve the Bernoulli polynomials, defined by
\[
 \frac{te^{xt}}{e^t-1}=\sum_{s\ge0}B_s(x)\frac{t^s}{s!}.
\]
For $u=\pm1$ put $v_{i,u}\coloneqq(z_i-uX)/q$. In the variable $x_i$
alone, define the low-frequency integral and the endpoint contribution by
\begin{equation}\label{eq:operators}
\begin{aligned}
 \mathsf{L}_i g&\coloneqq\sum_{|k|\le H_0}e(kz_i/q)
       \int_{-1}^1 g(x)e(-Rkx_i)\dd x_i,\\
 \mathsf{E}_i g&\coloneqq\sum_{u=\pm1}\sum_{s=1}^\ell
 \frac{-u}{R^s}\left.\partial_i^{s-1}g\right|_{x_i=u}
 \left[-\frac{B_s(\{v_{i,u}\})}{s!}
 -\sum_{0<|k|\le H_0}\frac{e(kv_{i,u})}{(2\pi\ii k)^s}\right].
\end{aligned}
\end{equation}
The operators in distinct coordinates commute. In the product below we
include every term, in particular those in which we evaluate derivatives
on several faces at once. With $A_q$ as in \eqref{eq:A}, set
\begin{equation}\label{eq:discrepancy}
 \begin{aligned}
 F_q(X)&\coloneqq A_q\left[z\mapsto
 \left(\prod_{i=1}^n(\mathsf{L}_i+\mathsf{E}_i)\right)g_R-I_0(X/q)\right],\\
 D_B(X)&\coloneqq\sum_{q\le KX}\bigl(A_q(0)(I_0(X/q)-I)+F_q(X)\bigr)
             -I\sum_{q>KX}A_q(0).
 \end{aligned}
\end{equation}
We have subtracted from the product in $F_q(X)$ only the term in which
every coordinate has frequency zero. Thus $D_B(X)$ is the difference
between the sum of the full products, averaged by $A_q$ for $q\le KX$,
and $IS$.

For $a\le B$ put $Y_a\coloneqq B/a$ and
$X_a\coloneqq\lfloor Y_a\rfloor+1/2$. Our formula for the second term is
\begin{equation}\label{eq:lowP}
\begin{aligned}
 B^{d-1}P_Q(B)\coloneqq{}&\frac12\sum_{a\le B}\mu(a)
 \left[\kappa_{X_a} X_a^d D_B(X_a)+IS(\kappa_{X_a}X_a^d-Y_a^d)-1\right]\\
 &-\frac{IS B^d}{2}\sum_{a>B}\frac{\mu(a)}{a^d}.
\end{aligned}
\end{equation}
Only finite sums (including complete residue sums), integrals, derivatives
and scalar series occur here. The formula is real, since opposite
frequencies and opposite unit numerators occur in conjugate pairs.
We estimate the error in the endpoint approximation for each $X$ before
summing over $a$.

\subsection{An exact smoothed divisor identity for the sharp box}
We separate the dependence of the kernel on $Q(x)$ from a rapidly
decreasing term independent of $x$. Put
\begin{align*}
 H_*(v)&\coloneqq\int_0^\infty \frac{w(u)}{u}\dd u
              -\sum_{j\ge1}\frac{w(|v|/j)}j,\\
 E_*(R)&\coloneqq\sum_{j\ge1}\frac{w(j/R)}j
              -\int_0^\infty \frac{w(u)}{u}\dd u.
\end{align*}
Then $\mathfrak h(1/R,y)=R(H_*(Ry)+E_*(R))$. Write $\der\coloneqq R\partial_R$
for logarithmic differentiation. For each positive integer $L$ define
the product Fej\'er weights by
\[
 f_L(m)\coloneqq\prod_{i=1}^n(1-|m_i|/L)_+,\qquad t_+\coloneqq\max(t,0).
\]

\begin{lemma}\label{lem:exact}
The function $H_*$ is an even Schwartz function of integral one. The
function $E_*$ and all its logarithmic derivatives decrease faster than
any power at infinity, and $\kappa_X=1+O_A(X^{-A})$ for every $A>0$.
For $L=\lceil(2B)^{100(n+1)}\rceil$, uniformly in half-integers
$3/2\le X\le2B$, we have
\begin{equation}\label{eq:exact}
 R_Q(X)=\kappa_X X^d\sum_{q\le KX}\sum_{m\in\Z^n}
 f_L(m)A_q(m)I_m(X/q)+O_Q(B^{-10}).
\end{equation}
For fixed $X$ we have equality without the error term if we take the
limit of the sum as $L\to\infty$.
\end{lemma}

\begin{proof}
For $f\in C_c^\infty(\R)$ and $T_{\mathrm P}>0$, we periodize
$f(\,\cdot\,/T_{\mathrm P})$ and evaluate its absolutely convergent
Fourier series at zero. This gives
\[
 \frac{1}{T_{\mathrm P}}\sum_{j\in\Z}f(j/T_{\mathrm P})-\int_\R f(u)\dd u
 =\sum_{j\ne0}\widehat f(T_{\mathrm P}j).
\]
By integration by parts the right side decreases rapidly as
$T_{\mathrm P}\to\infty$, even after any fixed number of applications
of $T_{\mathrm P}\partial_{T_{\mathrm P}}$. Take $T_{\mathrm P}=|v|>0$
and $f(u)=w(1/u)/u$ for $u>0$, extended by zero. The left side is then
$-H_*(v)$. The function $H_*$ is smooth away from zero by local
finiteness of the sum and constant near zero. It is therefore even and
Schwartz. The same estimate for $w(u)/u$ and $w(u)$ gives the assertions
about $E_*$ and $\kappa_X$, respectively.

To compute the mass, integrate the finite sum on $[0,T_{\mathrm M}]$
and substitute $u=v/j$ in its $j$th term. Each $u>0$ then occurs
$\lfloor T_{\mathrm M}/u\rfloor$ times, so as $T_{\mathrm M}\to\infty$,
\[
 \int_0^{T_{\mathrm M}} H_*(v)\dd v
 =\int_0^\infty w(u)\bigl(T_{\mathrm M}/u-\lfloor T_{\mathrm M}/u\rfloor\bigr)\dd u
 \longrightarrow\tfrac12.
\]
Indeed, after the change of variable $u\mapsto1/u$ the fractional part
$\{T_{\mathrm M}u\}$ has mean $1/2$ on each interval of length
$1/T_{\mathrm M}$. The transformed density is continuous, compactly
supported and of mass one, so we obtain the limit by subdividing into
these intervals. Evenness gives the full mass of $H_*$.

For an integer $k$ consider the sum
\[
 \sum_{l\ge1,\ l\mid k}\bigl(w(l/X)-w(|k|/(lX))\bigr).
\]
For $k\ne0$ it vanishes by the involution $l\mapsto |k|/l$. For $k=0$
every positive $l$ is allowed and the sum is $X/\kappa_X$. Insert
$\one_{l\mid k}=l^{-1}\sum_{a\bmod l}e(ak/l)$ and group the fractions
$a/l$ by their reduced denominator $q$. Writing $l=qj$ and using
\eqref{eq:kernel}, we obtain
\begin{equation}\label{eq:delta}
 \one_{k=0}=\kappa_X X^{-2}\sum_{q\ge1}\sum_{a\bmod q}^{*}e(ak/q)
 \mathfrak h(q/X,k/X^2).
\end{equation}
For $|k|\le X^2\max_C|Q|$ and $q>KX$, we have $qj/X>3/2$ and
$|k|/(qjX)<1/2$ for every $j\ge1$, since $K>4+4\max_C|Q|$. Thus only
$q\le KX$ contribute.

Apply \eqref{eq:delta} with $k=Q(x)$ for $x\in\Z^n\cap XC$ and group the
points by their residues $z$ modulo $q$. For $R=X/q$, the sum of the
kernel over one residue class is the value at $y=z/q$ of the periodic
function
\[
 \mathcal G_R(y)\coloneqq\sum_{j\in\Z^n}(\one_C g_R)((j+y)/R).
\]
Unfolding the integral over a period gives Fourier coefficients
$R^n I_m(R)$. The possible jumps in the $i$th variable lie at
$y_i\equiv\pm R\pmod1$. Each is at distance at least $1/(2q)$ from
$z_i/q$ modulo one because $X\in\Z+1/2$. The product Fej\'er means
therefore converge to $\mathcal G_R(z/q)$. The normalization in
\eqref{eq:exact} follows from $X^{-2}R^n=X^d q^{-n}$ and \eqref{eq:A}.

We quantify this convergence uniformly for $X\le2B$. At most
$O_n((1+R)^n)$ translates contribute at any point, and $g_R$ and its
first derivatives on $C$ are $O_Q((1+R)^2)$. Thus $\mathcal G_R$ and
its piecewise first derivatives are $O_Q((1+B)^{n+2})$. The Fej\'er
kernel has integral one over a period and satisfies
\[
 0\le\mathcal K_L(t)\coloneqq\frac1L\left|\sum_{j=0}^{L-1}e(jt)\right|^2
 \le\min\left(L,\frac1{4L\|t\|_{\R/\Z}^2}\right),
\]
where $\|t\|_{\R/\Z}$ is the distance to the nearest integer. Hence its
first absolute moment about zero is $O(\log(2L)/L)$, and its mass at
distances at least $1/(2q)$ is $O(q/L)$. In the product convolution at
$z/q$ we use the derivative bound where every displacement is less than
$1/(2q)$ and the supremum bound on the union of the coordinate tails.
The error at this point is
\[
 O_Q\bigl((1+B)^{n+2}(\log(2L)+q)/L\bigr).
\]
There are at most $\sum_{q\le KX}q^{n+1}\ll_Q B^{n+2}$ triples
$(q,a,z)$. Even with this bound the chosen $L$ gives a total error
$O_Q(B^{-10})$.
\end{proof}

\subsection{Uniform estimates for the modes}
We now estimate the error in replacing each high-frequency integral by
its first $\ell$ endpoint terms. Write $M\coloneqq\norm{m}$ and
$W_m\coloneqq\prod_i(1+|m_i|)^{-1}$. In estimates, $\mathcal L_R$ denotes
a factor bounded by a fixed power of $1+\log(2+R)$, which may vary from
line to line. Define $I_m^*(R)$ from \eqref{eq:mode} by replacing the
integral against $e(-Rm_i x_i)$ in every coordinate with $|m_i|>H_0$ by
\begin{equation}\label{eq:ibp}
 g\longmapsto-\sum_{u=\pm1}u e(-Rm_i u)
 \sum_{s=1}^{\ell}\frac{\left.\partial_i^{s-1}g\right|_{x_i=u}}
 {(2\pi\ii Rm_i)^s}.
\end{equation}
Write $V_m(R)\coloneqq I_m(R)-I_m^*(R)$.

\begin{lemma}\label{lem:modes}
For $R\ge1/K$ we have
\begin{equation}\label{eq:modes}
\begin{aligned}
 |I_0(R)-I|+|\der I_0(R)|&\ll_Q \mathcal L_R/R,\\
 |I_m(R)|&\ll_Q W_m\mathcal L_R/R &&(m\ne0),\\
 |\der I_m(R)|&\ll_Q W_m(1+M)\mathcal L_R &&(m\ne0),\\
 |V_m(R)|&\ll_Q H_0^{-\ell} W_m\mathcal L_R/R.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
We first take $R\ge1$. Fourier inversion gives
\[
 R H_*(RQ(x))=\int_\R\widehat H_*(t/R)e(tQ(x))\dd t.
\]
Since $H_*$ is even and has mass one,
$|\widehat H_*(v)-1|+|v\widehat H_*'(v)|\ll\min(v^2,1)$.
For the zero mode we may therefore bound both the difference from $I$
and the logarithmic derivative, apart from the rapidly decreasing term
$RE_*(R)$ and its derivative, by a constant times
\[
 \int_\R\min\bigl((t/R)^2,1\bigr)(1+|t|)^{-n/2}\log^n(2+|t|)\dd t.
\]
Here we used \eqref{eq:osc} with rank $n$. Splitting at $|t|=R$ and
using $n/2\ge2$ gives $O_Q(\mathcal L_R/R)$.

For $m\ne0$ we estimate the integral with phase $tQ(x)-Rm\cdot x$ at
each fixed $t$. Choose $C_0\ge2$ greater than twice the maximum of all
$|\partial_i Q|$ on a fixed enlargement of $C$. Call a coordinate large
at $t$ if $R|m_i|>C_0|t|$. In each such coordinate we integrate by parts
once against the full phase. Both the boundary and the interior terms
contain a factor $(R|m_i|)^{-1}$, since
\[
 \frac{R|m_i|}{t\partial_i Q(x)-Rm_i}
\]
and all its derivatives of fixed order are uniformly bounded on the
enlarged cube. If there are $k$ large coordinates, we have fixed at most
$k$ coordinates at endpoints. The remaining quadratic rank is at least
$\max(n-2k,0)$. In every other coordinate we have
$1+|m_i|\ll_Q 1+|t|/R$. Thus by \eqref{eq:osc} the integral over $C$ is
bounded by a constant times
\[
 W_m R^{-k}(1+|t|/R)^n
 (1+|t|)^{-\max(n-2k,0)/2}\log^n(2+|t|).
\]

The factor $(1+|t|/R)^n$ is harmless against the Schwartz weight
$\widehat H_*(t/R)$. When $k=0$, some $|m_i|\ge1$, so $|t|\gg_Q R$
and the integral in $t$ is $O_Q(W_m\mathcal L_R R^{1-n/2})$. For $k=1$
the rank is at least two, so integration of $(1+|t|)^{-1}$ with the
logarithms and the Schwartz weight gives $O_Q(W_m\mathcal L_R/R)$
including the prefactor. For $k\ge2$ we bound the remaining box integral
trivially after integration by parts and obtain $O_Q(W_m R^{1-k})$.
For $\der I_m$ we differentiate before selecting the large coordinates.
Differentiation either replaces the Schwartz weight by another such
weight or inserts the amplitude $-2\pi\ii Rm\cdot x$, whose smooth norms
are $O_n(RM)$. This gives the asserted derivative bound.

For the difference $V_m$ we integrate by parts $\ell+1$ times against
the linear exponential alone in each coordinate with $|m_i|>H_0$.
Besides \eqref{eq:ibp}, we obtain an endpoint term with $\ell$
derivatives and an interior integral with $\ell+1$ derivatives, both with
denominator $(2\pi\ii Rm_i)^{\ell+1}$. On expanding the product and
subtracting $I_m^*$, every surviving term contains at least one of these
two remainders. In that coordinate
$|m_i|^{-\ell-1}\ll H_0^{-\ell}(1+|m_i|)^{-1}$.

To account for the powers of $R$, note that derivatives of $e(tQ(x))$
are the same exponential times polynomials in $t$ with smooth polynomial
coefficients in $x$. After extraction of the frequency powers, an
endpoint term of index $s$ has a factor bounded by
$R^{-s}(1+|t|)^{s-1}$, including $s=\ell+1$. The last interior term has
a factor bounded by $R^{-\ell-1}(1+|t|)^{\ell+1}$. Thus we retain a
factor $R^{-1}$ per endpoint up to powers of $1+|t|/R$. In each remaining
interior coordinate large at $t$ we again integrate once against the full
phase. This gives a further $R^{-1}$ even for an interior remainder for
which we have already extracted the frequency factor.

Let $k$ now count the prescribed endpoints and these additional
integrations. As before, at most $k$ coordinates have been fixed. Before
multiplication by the Schwartz weight the resulting bound is
\[
 \ll_Q W_m H_0^{-\ell}R^{-k}(1+|t|/R)^{O_n(1)}
 (1+|t|)^{-\max(n-2k,0)/2}\log^n(2+|t|).
\]
If $k=0$, at least one high-frequency coordinate remains in the interior
and is not large at $t$, whence $|t|\gg_Q R$. Integrating in the same
three ranges of $k$ proves the last bound in \eqref{eq:modes}.

For the constant summand $RE_*(R)$ in $g_R$ we integrate the linear
exponentials directly. Each nonzero coordinate gives a factor
$O((R|m_i|)^{-1})$, and the endpoint formula is exact in every
high-frequency coordinate. Rapid decay also suffices after logarithmic
differentiation. Finally, on $1/K\le R<1$ all extra powers of $1/R$ in
these estimates are bounded in terms of $Q$, so the same bounds hold.
\end{proof}

\subsection{Cancellation on the reciprocal cone}
We need separate estimates for the size of the correction and for the
error in the endpoint approximation. In four variables we can estimate
the error by absolute values, but for the correction itself we need
cancellation in $q$ when $D(m)=0$. Put $\gamma\coloneqq1/2$ for $n=4$
and $\gamma\coloneqq0$ for $n=5,6$.

\begin{lemma}\label{lem:blocks}
For $X,L$ as in Lemma~\ref{lem:exact}, with $R=X/q$ inside the sums,
we have
\begin{align}
 \sum_{q\le KX}\left(A_q(0)(I_0(R)-I)+
 \sum_{m\ne0}f_L(m)A_q(m)I_m(R)\right)
 &\ll_{Q,\eps} B^\eps X^{-1+\gamma},\label{eq:sizeblock}\\
 \sum_{q\le KX}\sum_m f_L(m)A_q(m)V_m(R)
 &\ll_{Q,\eps} H_0^{-\ell}B^\eps X^{-1+2\gamma}.
 \label{eq:errblock}
\end{align}
\end{lemma}

\begin{proof}
We restrict $q$ to a dyadic interval $T_1\le q<2T_1$ with $q\le KX$, so
$R\asymp X/T_1$. The weights vanish for $M\ge L$, and
$\sum_{M\le L}W_m\ll_n\log^n(2L)$ by summing separately in each
coordinate. For $D(m)\ne0$ in this range we also have
$\tau(|D(m)|)\ll_{Q,\eps}B^\eps$ since $|D(m)|\ll_Q L^2$ and $L$ is
polynomially bounded in $B$. Indeed, for every $\delta>0$ the inequality
$j+1\le p^{j\delta}$ holds for every $j\ge0$ at all sufficiently large
primes $p$. At each remaining prime a constant factor independent of $j$
suffices. Throughout the proof we start with a smaller $\eps$ to absorb
fixed powers of logarithms, including the number of dyadic intervals.

For $n=5,6$, and for $n=4$ when $D(m)\ne0$, Lemma~\ref{lem:arithmetic}
gives $\sum_{T_1\le q<2T_1}|A_q(m)|\ll_{Q,\eps}B^\eps/T_1$, using
\eqref{eq:complete} for $n=6$. The factor $1/R$ in \eqref{eq:modes}
is $O(T_1/X)$. Summing with the weights $W_m$ therefore gives
$O_{Q,\eps}(B^\eps/X)$ on this interval in \eqref{eq:sizeblock} and the
same bound times $H_0^{-\ell}$ in \eqref{eq:errblock}.

It remains to treat $n=4$ and $D(m)=0$. The bound
$|A_q(m)|\ll_Q1/q$ gives $O_{Q,\eps}(B^\eps T_1/X)$ by absolute values
in \eqref{eq:sizeblock}, again with the extra factor $H_0^{-\ell}$ in
\eqref{eq:errblock}. Since $T_1\le KX$, this proves \eqref{eq:errblock}.
For \eqref{eq:sizeblock} we seek a second bound that decreases with $T_1$.

Fix the part $b$ of $q=bl$ supported on the bad primes. Let $\mathcal J$
be the interval of values of $R=X/q$ in the present range of $q$, and put
\[
 \mathcal V(G)\coloneqq\sup_{R\in\mathcal J}|G(R)|
            +\Var_{\mathcal J}(G),
\]
where the second term is the total variation. Since $R$ is monotone in
$l$, partial summation and the interval bound in \eqref{eq:cone} give
\[
 \left|\sum_{\substack{T_1\le bl<2T_1\\bl\le KX}}
 \frac{\chi(l)\varphi(l)}{l^2}G(X/(bl))\right|
 \ll_Q \frac{b\log(2T_1)}{T_1}\,\mathcal V(G).
\]
For $b>T_1$ there is at most the term $l=1$, for which this bound still
holds. We include $A_b(m)$ in $G$. Since $\mathcal J$ has logarithmic
length at most $\log 2$, we can bound the variation of a smooth $G$ by
$(\log 2)\sup_{\mathcal J}|\der G|$. In particular,
\eqref{eq:modes} gives
$\mathcal V(A_b(0)(I_0-I))\ll_Q \mathcal L_{X/T_1}T_1/(bX)$.
There are at most $(1+\log(2T_1))^{O_Q(1)}$ possible $b$, by counting the
exponents of the finitely many bad primes. Thus the zero mode contributes
$O_{Q,\eps}(B^\eps/X)$ after summation over $b$.

For the modes with at least two nonzero coordinates we claim that
\begin{equation}\label{eq:nonaxis}
 \sum_{\substack{M\le L,\ D(m)=0\\\#\{i:m_i\ne0\}\ge2}}(1+M)W_m
 \ll\log^3(2L).
\end{equation}
Choose $i$ with $|m_i|=M$ and fix the other three coordinates. Write
$m=m'+m_i e_i$, where $e_i$ is the $i$th basis vector. The polynomial
$D(m'+t e_i)$ has at most two roots unless it vanishes identically.
In the latter case the vectors $m'$ and $e_i$ would span a totally
isotropic plane over $\Q$ for $\adj J$, since $m'\ne0$ and its $i$th
coordinate vanishes. In a rational basis beginning with these
two vectors the matrix would have the form
\[
 \begin{pmatrix}0&A\\A^t&B'\end{pmatrix},
 \qquad \det\begin{pmatrix}0&A\\A^t&B'\end{pmatrix}=(\det A)^2.
\]
This is impossible because a rational change of basis preserves the
determinant square class and $\det(\adj J)=(\det J)^3$ is nonsquare.
The factor $1+M$ cancels the weight at $i$, leaving three harmonic sums,
which proves \eqref{eq:nonaxis}. By \eqref{eq:modes} and
$|A_b(m)|\ll_Q1/b$, the sum of $\mathcal V(f_L(m)A_b(m)I_m)$ over
these modes is $O_{Q,\eps}(B^\eps/b)$.

On an isotropic coordinate axis the factor $1+M$ would cancel the only
decaying weight. We instead sum the first endpoint terms along the axis
before estimating their variation. For $m=k e_i$ with $k\ne0$ and
$D(e_i)=0$, two integrations by parts against the linear exponential
give the first endpoint term
\[
 -\sum_{u=\pm1}\frac{u e(-Rku)}{2\pi\ii Rk}F_{i,u}(R),\qquad
 F_{i,u}(R)\coloneqq\int_{x_i=u,\ x\in C}g_R(x)\dd x_{\widehat i},
\]
where $\dd x_{\widehat i}$ omits coordinate $i$. The rank on the face is
at least two, so Fourier inversion and \eqref{eq:osc} give
$|F_{i,u}|+|\der F_{i,u}|\ll_Q\mathcal L_R$.

The remaining terms have denominator $(2\pi\ii Rk)^2$. Their numerators
are face integrals of $\partial_i g_R$ and a box integral of
$\partial_i^2g_R$ against the linear exponential, up to signs and
endpoint phases. In the Fourier representation, the face integrals have
a factor $(1+|t|)(1+|t|)^{-1}$ from differentiation and rank at least
two. For the box integral the corresponding factor is
$(1+|t|)^2(1+|t|)^{-2}$ by rank four. Integrating with the logarithms in
\eqref{eq:osc} and the Schwartz weight at scale $R$ gives
$O_Q(R\mathcal L_R)$ in both cases. Logarithmic differentiation either
changes the weight, differentiates the prefactor, or introduces a factor
of size $O(R|k|)$ from the phase. Thus the remaining terms are
$O_Q(\mathcal L_R/(Rk^2))$ and their logarithmic derivatives are
$O_Q(\mathcal L_R/|k|)$. After multiplication by $f_L(k e_i)A_b(k e_i)$
their total contribution to the sum of the variation norms is
$O_{Q,\eps}(B^\eps/b)$.

To sum the first endpoint terms, observe that $A_b(k e_i)$ depends only
on $(k,b)$. Indeed, multiplication of $k$ by a unit modulo $b$ can be
undone by scaling $z$ in \eqref{eq:A} and permuting the unit numerators,
since $Q$ is homogeneous of degree two. By the Chinese remainder theorem
the units act transitively on residues with a fixed greatest common
divisor with $b$. M\"obius inversion on the divisors of $b$ and
\eqref{eq:complete} now give
\[
 A_b(k e_i)=\sum_{h\mid b,\ h\mid k}\beta_{b,i}(h),\qquad
 \beta_{b,i}(h)\coloneqq\sum_{r\mid h}\mu(h/r)A_b(r e_i),\qquad
 |\beta_{b,i}(h)|\ll_Q\tau(b)/b.
\]
For fixed $u$ and $h$ the sum to estimate is
\[
 \sum_{\substack{0<|k|<L\\h\mid k}}(1-|k|/L)\frac{e(-Rku)}{k}.
\]
Its supremum is $O(\log(2L))$. Put $T_{\mathrm F}\coloneqq L/h$.
If $T_{\mathrm F}<1$ the sum is empty. Otherwise, writing $k=hj$ and
differentiating in $R$ gives
\[
 -2\pi\ii u\bigl(\mathcal K_{T_{\mathrm F}}(hR)-1\bigr),\qquad
 \mathcal K_{T_{\mathrm F}}(t)=\sum_{j\in\Z}(1-|j|/T_{\mathrm F})_+e(jt).
\]
For nonintegral $T_{\mathrm F}\ge1$ the Fourier coefficients are a
convex combination of those for the two adjacent integers, by linear
interpolation in $1/T_{\mathrm F}$. Thus $\mathcal K_{T_{\mathrm F}}$
is nonnegative and has mass one in this case as well. Integrating the
absolute derivative over $\mathcal J$ and counting periods of length
$1/h$ gives total variation $O(|\mathcal J|+1/h)=O(1+X/T_1)$.

We have $\mathcal V(F_{i,u}(R)/R)\ll_Q\mathcal L_{X/T_1}T_1/X$. By the
product rule for total variation, the product of $F_{i,u}(R)/R$ with the
sum over $k$ therefore has supremum plus variation
$O_{Q,\eps}(B^\eps)$, since $X/T_1\ge1/K$. Summing with the coefficients
$\beta_{b,i}(h)$ gives $O_{Q,\eps}(B^\eps/b)$, as $\tau(b)^2$ is bounded by
an arbitrarily small power of $B$ up to a constant.

Multiplying by $O_Q(b\log(2T_1)/T_1)$ from partial summation and summing
over $b$, we obtain $O_{Q,\eps}(B^\eps/T_1)$ for all nonzero modes on the
cone in this interval. Together with the absolute bound this gives
\[
 O_{Q,\eps}\bigl(B^\eps\min(T_1/X,1/T_1)\bigr)
 =O_{Q,\eps}(B^\eps X^{-1/2}).
\]
Summing over dyadic intervals proves \eqref{eq:sizeblock}.
\end{proof}

\subsection{Evaluation of the high frequencies}
We now sum the endpoint terms in \eqref{eq:ibp} and identify the result
with the operators in \eqref{eq:operators}. We will prove that uniformly
for half-integers $3/2\le X\le2B$,
\begin{equation}\label{eq:approx}
\begin{aligned}
 D_B(X)&\ll_{Q,\eps} B^\eps X^{-1+\gamma},\\
 R_Q(X)&=\kappa_X X^d(IS+D_B(X))
 +O_{Q,\eps}\bigl(B^\eps H_0^{-\ell}X^{d-1+2\gamma}+B^{-10}\bigr).
\end{aligned}
\end{equation}
First replace $D_B(X)$ in these two assertions by
\[
 \sum_{q\le KX}\sum_m f_L(m)A_q(m)I_m^*(X/q)-IS,
\]
where $L$ is as in Lemma~\ref{lem:exact}. For the second assertion use
\eqref{eq:exact} and subtract the sum of the remainders estimated in
\eqref{eq:errblock} of Lemma~\ref{lem:blocks}. For the first, the
expression with $I_m$ in place
of $I_m^*$ is the left side of \eqref{eq:sizeblock} minus
$I\sum_{q>KX}A_q(0)$. The tail is $O_{Q,\eps}(X^{-1+\eps})$ by
Lemma~\ref{lem:arithmetic}, and $H_0^{-\ell}X^\gamma\ll1$ by
\eqref{eq:orders}, so \eqref{eq:errblock} suffices here as well.

To remove the Fej\'er weights, expand \eqref{eq:A} and combine the phase
$e(kz_i/q)$ with the endpoint phase in \eqref{eq:ibp}. Their product is
$e(kv)$ with $v=v_{i,u}=(z_i-uX)/q$, so
$\|v\|_{\R/\Z}\ge1/(2q)$. For $s\ge1$ we have, with symmetric summation,
\[
 \sum_{k\ne0}\frac{e(kv)}{(2\pi\ii k)^s}=-\frac{B_s(\{v\})}{s!}.
\]
Indeed, the nonzero Fourier coefficients follow by integration by parts
from $B_1(x)=x-1/2$, $B_s'=sB_{s-1}$ and $B_s(1)=B_s(0)$ for $s\ge2$.
The polynomials have mean zero for $s\ge1$. At nonintegral $v$ the
Fej\'er means converge by continuity, and the symmetric sums converge
by geometric summation and partial summation for $s=1$, absolutely for
$s\ge2$.

The same argument quantifies the passage from the weighted sum to the
full series. For $s=1$ every interval sum of $e(kv)$ is $O(q)$.
Partial summation gives $O(q/L)$ for the tail $|k|\ge L$, and the
correction from the weight $|k|/L$ for $0<|k|<L$ is also $O(q/L)$
by summing separately over the two signs. For $s\ge2$ the two errors
together are bounded by a constant times
\[
 \sum_{k\ge L}k^{-s}+L^{-1}\sum_{1\le k<L}k^{1-s}
 \ll \log(2L)/L.
\]
For the low frequencies the total change in the weights is
$\sum_{|k|\le H_0}|k|/L\ll H_0^2/L$. Subtracting
the unweighted low part of the full series gives precisely the bracket
in \eqref{eq:operators}.

To bound the accumulated error, group all endpoint terms at a fixed
$u,s$ and regard $R^{-s}$ as part of the derivative evaluation. For each
coordinate the sum of absolute coefficients, counting each low integral
with its interval length, is $O_\ell(1+H_0+\log(2L))$ for either choice
of weights. For the difference of the two operators the corresponding
bound is $O_\ell((q+H_0^2+\log(2L))/L)$ by the preceding estimates.
Every mixed derivative of $g_R$ of total order $j$ used here has
supremum $O_{Q,\ell,n}((1+R)^{j+1})$, by the representation in terms
of $H_*$ and $E_*$. Since each factor $R^{-s}$ accompanies only $s-1$
derivatives and $R\ge1/K$, the resulting bound after these factors are
included is $O_Q(1+R)$.

We telescope the difference of the two products one coordinate at a
time. The average over $z$ in \eqref{eq:A} has mass one in absolute
value for each unit numerator, and there are $O_Q(B^2)$ pairs of moduli
and unit numerators. Thus even after multiplication by $\kappa_X X^d$
the error is
\[
 \ll_Q B^{d+3}(1+H_0+\log(2L))^{n-1}
       \frac{B+H_0^2+\log(2L)}{L}\ll_Q B^{-10}.
\]
By \eqref{eq:discrepancy} the resulting sum before multiplication, less
$IS$, is exactly $D_B(X)$. This proves \eqref{eq:approx}.

\begin{proof}[Proof of Theorem~\ref{thm:main} for $4\le n\le6$]
The closed boxes $Y_aC$ and $X_aC$ contain the same lattice points,
even when $Y_a$ is an integer. We may therefore replace $R_Q(Y_a)$ by
$R_Q(X_a)$ in \eqref{eq:mobius}. Insert \eqref{eq:approx} and subtract
the full series
\[
 cB^d=\frac{IS B^d}{2}\sum_{a\ge1}\frac{\mu(a)}{a^d}.
\]
The terms with $a\le B$ give the first line of \eqref{eq:lowP}, and the
remaining terms give its last line. Since $X_a\asymp B/a$ and
$d-1+2\gamma>1$, the total error is
\[
 \ll_{Q,\eps} H_0^{-\ell}B^{d-1+2\gamma+\eps}+B^{-9}.
\]
Before the factor $B^\eps$, the exponent in the first term is
$2-22/20=9/10$ for $n=4$ and $d-1-2/20$ for $n=5,6$. Taking a fixed
sufficiently small $\eps$ gives $O_Q(B^{d-1-1/40})$ in all three cases.

It remains to bound the correction itself. We retain both the subtraction
of the origin and the tail in \eqref{eq:lowP}, each of size $O_Q(B)$.
Since $\kappa_X=1+O_Q(X^{-1})$ and $|X_a-Y_a|\le1/2$, the power
differences contribute $O_Q(\sum_{a\le B}Y_a^{d-1})$. By the first
line of \eqref{eq:approx}, the terms involving $D_B$ contribute
\[
 \ll_{Q,\eps}B^\eps\sum_{a\le B}Y_a^{d-1+\gamma}
 \ll_{Q,\eps}B^{d-1+\gamma+\eps},
\]
since $d-1+\gamma>1$. Dividing by $B^{d-1}$ gives
$P_Q(B)\ll_{Q,\eps}B^{\gamma+\eps}$, as claimed. Finally,
Lemmas~\ref{lem:osc} and \ref{lem:positive} give $c>0$.
\end{proof}

\section{The closed faces in seven or more variables}\label{sec:faces}
Under the hypotheses of Theorem~\ref{thm:main} with $n\ge7$, we express
the second term as a sum over the faces of the original cube.
On each residue class we apply Euler--Maclaurin summation
in the coordinate directions. The terms of first order in the mesh size
are integrals over single faces. In this range of dimensions we can sum
them absolutely over the moduli and estimate all higher orders together.

Write $\sum_{i,u}$ for the sum over $1\le i\le n$ and $u=\pm1$. We use
the integrals and the periodic function
\begin{equation}\label{eq:faces}
 \begin{aligned}
 \mathcal F_C(t)&\coloneqq\int_C e(tQ(x))\dd x, &
 \mathcal F_{i,u}(t)&\coloneqq\int_{x_i=u,\ x\in C}e(tQ(x))\dd x_{\widehat i},\\
 \mathfrak I_{i,u}&\coloneqq\int_\R \mathcal F_{i,u}(t)\dd t, &
 \mathcal W(t)&\coloneqq\tfrac12-\{t\}.
 \end{aligned}
\end{equation}
Here $\dd x_{\widehat i}$ denotes integration in all coordinates except
$x_i$. On each face the quadratic rank is at least $n-2$, so the integral
defining $\mathfrak I_{i,u}$ converges absolutely by \eqref{eq:osc}. The correction
in Theorem~\ref{thm:main} is
\begin{equation}\label{eq:faceP}
 P_Q(B)\coloneqq\frac12\sum_{a\ge1}\frac{\mu(a)}{a^{d-1}}
 \sum_{q\ge1}q\sum_{i,u}\mathfrak I_{i,u}\,
 A_q\left[z\mapsto \mathcal W\left(\frac{B/a-uz_i}{q}\right)\right].
\end{equation}
Absolute convergence here is understood after evaluation of the complete
sums $A_q$. A lattice point on either of the two opposite faces has
endpoint weight $\mathcal W(0)=1/2$.

\subsection{Summation on a closed interval}
We first determine the endpoint weights for a single arithmetic
progression. The distinction between a closed and a half-open interval
matters when the lower endpoint belongs to the progression.

\begin{lemma}\label{lem:euler}
Let $Y>0$, let $q\ge1$ and $z$ be integers, and put $h_0\coloneqq q/Y$.
For $f\in C^2[-1,1]$ and $P_2(t)\coloneqq\{t\}^2-\{t\}+1/6$ we have
\begin{equation}\label{eq:euler}
\begin{aligned}
 h_0\!\sum_{\substack{j\in\Z\\ |z+qj|\le Y}} f((z+qj)/Y)
 ={}&\int_{-1}^1f(x)\dd x+h_0\sum_{u=\pm1}\mathcal W((Y-uz)/q)f(u)\\
 &+\frac{h_0^2}2\sum_{u=\pm1}uP_2((Yu-z)/q)f'(u)\\
 &-\frac{h_0^2}2\int_{-1}^1P_2((Yx-z)/q)f''(x)\dd x.
\end{aligned}
\end{equation}
For each sign $u$, the discrete Fourier coefficients of
$z\mapsto \mathcal W((Y-uz)/q)$ on $\Z/q\Z$ have sum of absolute values
$O(\log(2q))$, uniformly in $Y$. The ordinary Fourier coefficients of
$P_2$ are absolutely summable.
\end{lemma}
\begin{proof}
The right-continuous function $b_z(x)\coloneqq\{(Yx-z)/q\}-1/2$ has slope
$1/h_0$ between successive sites $(z+qj)/Y$ and a jump of $-1$ at each
site. Thus $\dd x-h_0\dd b_z$ has mass $h_0$ at each site and vanishes
elsewhere. Integrating $f$ against this measure on $(-1,1]$ gives
\[
 \int_{-1}^1 f(x)\dd x-h_0[b_zf]_{-1}^1+h_0\int_{-1}^1 b_z(x)f'(x)\dd x.
\]
The function $P_2((Yx-z)/q)$ is continuous and piecewise smooth, with
derivative $2b_z(x)/h_0$ between sites. Integration by parts in the last
integral therefore gives the two terms of order $h_0^2$ in \eqref{eq:euler}.
At the upper endpoint the weight is $-b_z(1)=\mathcal W((Y-z)/q)$. Including
the lower endpoint changes its weight to
\[
 b_z(-1)+\one_{(Y+z)/q\in\Z}=\mathcal W((Y+z)/q),
\]
as required for the closed interval.

The sampled values of $\mathcal W$ have cyclic variation at most two. Indeed,
the steps have magnitude $1/q$ except for the step across the jump.
Taking a first difference in the normalized discrete Fourier sum bounds
the absolute value of the coefficient at $1\le j<q$ by
\[
 \frac{2}{q|1-e(j/q)|}\ll\frac1{\min(j,q-j)}.
\]
The constant coefficient has absolute value at most $1/2$, so summation
gives the claimed logarithmic bound. The continuous periodic function
$P_2$ has mean zero. Two integrations by parts give its coefficients
$1/(2\pi^2j^2)$ for $j\ne0$, and the absolutely convergent Fourier series
equals $P_2$ by Fej\'er convergence.
\end{proof}

Expanding $\mathcal W$ in the finite Fourier series and applying \eqref{eq:complete}
to each frequency, we obtain, uniformly in $Y$,
\begin{equation}\label{eq:facebound}
 q\left|A_q[z\mapsto \mathcal W((Y-uz_i)/q)]\right|\ll_Q q^{2-n/2}\log(2q).
\end{equation}
Since $2-n/2<-1$ and $d-1>1$, the series \eqref{eq:faceP} converges
absolutely and uniformly in $B$. Its terms are real, as we see by pairing
opposite numerators in $A_q$ and opposite frequencies in the integral
for $\mathfrak I_{i,u}$.

\subsection{The exponential sum near a rational number}
We now apply \eqref{eq:euler} in all $n$ coordinates. For $Y\ge1$ and a
reduced fraction $b/q$ with $1\le q\le Y$, write $h_0\coloneqq q/Y$ and
set
\[
 \mathcal T_Y(\alpha_{\mathrm{arc}})\coloneqq\sum_{x\in\Z^n\cap YC}e(\alpha_{\mathrm{arc}} Q(x)),\qquad
 \mathcal H_{q,b}[f]\coloneqq\sum_{z\bmod q}e(bQ(z)/q)f(z).
\]
The endpoint weight in coordinate $i$ is
$w_{i,u}(z)\coloneqq \mathcal W((Y-uz_i)/q)$.

\begin{lemma}\label{lem:arc}
For $Y\ge1$, $1\le q\le Y$, $(b,q)=1$ and $|t|\le Y/q$, we have
\begin{equation}\label{eq:arc}
\begin{aligned}
 \mathcal T_Y(b/q+t/Y^2)
 ={}&h_0^{-n}\left(\mathcal H_{q,b}[1]\mathcal F_C(t)+h_0\sum_{i,u}
 \mathcal H_{q,b}[w_{i,u}]\mathcal F_{i,u}(t)\right)\\
 &+O_Q\left(Y^n q^{-n/2}h_0^2(1+|t|)^{2-n/2}\log^{2n}(2Y)\right).
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
On the residue class $z\bmod q$ the rational part of the phase contributes
the constant $e(bQ(z)/q)$. After scaling by $Y$, the remaining exponential
is $e(tQ(x))$ on $C$. Apply \eqref{eq:euler} in each scaled coordinate
and factor out $h_0^{-n}$. Choosing the integral of order zero in every
coordinate gives the first term in parentheses in \eqref{eq:arc}.
Choosing a first-order endpoint term in just one coordinate gives the
second.

Consider a remaining term of degree $k$ in $h_0$, where $2\le k\le2n$,
and suppose that $s$ coordinates are fixed at endpoints. In each free
coordinate the power of $h_0$ equals the order of differentiation, whereas
at an endpoint it exceeds that order by one. The weights depend only on
their own coordinates, so all $k-s$ derivatives fall on $e(tQ(x))$.
After removing this exponential, the amplitude is a polynomial of bounded
degree with coefficients $O_Q((1+|t|)^{k-s})$.

Expand the weights by Lemma~\ref{lem:euler}. Each choice of frequencies
introduces a linear character in $z$, so the complete sum is
$O_Q(q^{n/2})$ by \eqref{eq:complete}. In the free variables the harmonics
of $P_2$ introduce only linear twists. The remaining quadratic polynomial
has rank $r\ge n-2s$, so by \eqref{eq:osc} the integral for each choice
of frequencies is
\[
 \ll_Q (1+|t|)^{k-s-r/2}\log^n(2+|t|)
 \le (1+|t|)^{k-n/2}\log^n(2+|t|).
\]
For $s=n$ the same estimate follows directly from the amplitude bound.
The sum of the absolute values of the Fourier coefficients is
$O_n(\log^n(2q))$, which also justifies integrating term by term.
Restoring the factor $h_0^{k-n}$, we obtain the error bound in
\eqref{eq:arc} multiplied by at most a constant times
\[
 \bigl(h_0(1+|t|)\bigr)^{k-2}\le 2^{k-2},
\]
since $h_0\le1$ and $h_0|t|\le1$. There are only boundedly many terms
for fixed $n$.
\end{proof}

\subsection{Integration over the arcs}
We integrate the expansion on intervals about reduced fractions. The
resulting formula counts integral zeros of all contents, including the
origin.

\begin{proposition}\label{prop:affine}
For $n\ge7$, $Y\ge1$ and $E\coloneqq\max(n/2,n-4)$, we have
\begin{equation}\label{eq:affine}
\begin{aligned}
 R_Q(Y)={}&ISY^d+Y^{d-1}\sum_{q\ge1}q\sum_{i,u}\mathfrak I_{i,u}
 A_q[z\mapsto \mathcal W((Y-uz_i)/q)]\\
 &+O_Q(Y^E\log^{2n+3}(2Y)).
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
By orthogonality, $R_Q(Y)$ is the integral of $\mathcal T_Y$ over
$\R/\Z$. Partition the circle at the mediants of consecutive reduced
fractions of denominator at most $\lfloor Y\rfloor$, using
periodic translates at zero. Consecutive fractions $b/q<b'/q'$ satisfy
\[
 b'q-bq'=1,\qquad \lfloor Y\rfloor<q+q'\le2\lfloor Y\rfloor.
\]
To see this, start with $0/1$ and $1/1$. Between two unimodular neighbors
the column of any strictly intermediate fraction is a positive integral
combination of their columns. The unique fraction of least denominator
between them is therefore their mediant. Inserting each mediant when its
denominator is reached preserves unimodularity on both sides, proving
the assertions by induction. In the variable $t=Y^2(\alpha_{\mathrm{arc}}-b/q)$ the
distance from the center to the boundary on the side of $b'/q'$ is
\[
 \frac{Y^2}{q(q+q')}\in\left[\frac{Y}{2q},\frac{Y}{q}\right],
\]
since $q+q'\ge\lfloor Y\rfloor+1>Y$. The same bounds hold on the other side, so we
may use \eqref{eq:arc} throughout each interval.

There are at most $q$ arcs of denominator $q$. Using
$\dd\alpha_{\mathrm{arc}}=Y^{-2}\dd t$ and $h_0=q/Y$, we bound the integrated error by
\[
 \ll_Q Y^{n-4}\log^{2n}(2Y)\sum_{q\le\lfloor Y\rfloor}q^{3-n/2}
 \int_0^{Y/q}(1+t)^{2-n/2}\dd t.
\]
The integral is bounded because $2-n/2<-1$. The sum of $q^{3-n/2}$ is
$O(Y^{1/2})$ for $n=7$, $O(\log(2Y))$ for $n=8$ and $O(1)$ for $n\ge9$.

For the terms of orders $j=0,1$ in the parentheses in \eqref{eq:arc},
we extend each integral in $t$ to $\R$. At fixed $q$ the sum over
numerators of the absolute values of the prefactors is
\[
 \ll_Q Y^{n-2-j}q^{1+j-n/2}\log^j(2q)
\]
by \eqref{eq:complete} and Lemma~\ref{lem:euler}. The rank in the
integral is at least $n-2j$. Summing \eqref{eq:osc} over dyadic intervals
starting at $|t|=Y/(2q)$ bounds the omitted tails by
\[
 \ll_Q (Y/q)^{1+j-n/2}\log^n(2Y).
\]
The product of these bounds is $O_Q(Y^{n/2-1}\log^{n+1}(2Y))$ per
denominator. The completed integrals are $I$ and $\mathfrak I_{i,u}$, independent
of the fractions. Extending the denominator sums to infinity introduces
an error
\[
 \ll_Q Y^{n-2-j}\sum_{q>\lfloor Y\rfloor}q^{1+j-n/2}\log^j(2q)
 \ll_Q Y^{n/2}\log^j(2Y),
\]
since $1+j-n/2<-1$. Finally,
$q^{-n}\sum_{b\bmod q}^*\mathcal H_{q,b}[f]=A_q[f]$. The term of
order zero thus gives $ISY^d$, while the factor $h_0=q/Y$ at order one
gives the face sum in \eqref{eq:affine}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} for $n\ge7$]
Insert \eqref{eq:affine} into the content identity \eqref{eq:mobius}.
The sum of the errors is $O_Q(B^E\log^{2n+3}(2B))$ because $E>1$.
Removing the origin contributes $O(B)$. Extending both content sums
to infinity also contributes $O_Q(B)$ by \eqref{eq:facebound} and
$B^v\sum_{a>B}a^{-v}\ll_v B$ for $v=d,d-1$. This proves \eqref{eq:main}
with the correction \eqref{eq:faceP} and with $c>0$ by
Lemmas~\ref{lem:osc} and \ref{lem:positive}. The difference $d-1-E$ is
$1/2$ for $n=7$ and one for $n\ge8$.

To compute the variation between successive integers and the mean on
the integers, we first evaluate the sum of the face integrals.
Integrating $\sum_i\partial_i(x_i e(tQ(x)))$ over $C$ gives
\[
 \sum_{i,u}\mathcal F_{i,u}(t)=n\mathcal F_C(t)+2t\mathcal F_C'(t),
\]
since $x_i$ times the outward normal component equals one on either
$i$-face and $x\cdot\nabla Q(x)=2Q(x)$. Integrate in $t$ over
$[-T_{\mathrm I},T_{\mathrm I}]$ and integrate the derivative term by
parts. By \eqref{eq:osc} the boundary term
$2[t\mathcal F_C(t)]_{-T_{\mathrm I}}^{T_{\mathrm I}}$ tends to zero
as $T_{\mathrm I}\to\infty$, leaving
\begin{equation}\label{eq:faceidentity}
 \sum_{i,u}\mathfrak I_{i,u}=dI.
\end{equation}

For fixed $a,q,z_i,u$, the function $\mathcal W((B-auz_i)/(aq))$ can jump
only at integers. By right continuity its change from $B=m$ to $m+v$
is $-v/(aq)$ for $m\in\Z$ and $0\le v<1$, even if it jumps at $m$.
On the integers its average over a period of length $aq$ is
\[
 \frac12-\frac1{aq}\sum_{j=0}^{aq-1}\frac{j}{aq}=\frac1{2aq}.
\]
Both quantities are independent of $z$, so in \eqref{eq:faceP} they
multiply $A_q(0)$. By \eqref{eq:faceidentity} and \eqref{eq:mobius},
the common factor after cancellation of $aq$ is
\[
 \frac12\sum_{a\ge1}\frac{\mu(a)}{a^d}\sum_{q\ge1}A_q(0)
 \sum_{i,u}\mathfrak I_{i,u}=\frac{dIS}{2\zeta(d)}=dc.
\]
Thus $P_Q(m+v)=P_Q(m)-dcv$ for positive integers $m$, and the mean of
$P_Q$ on the integers is $dc/2$. Indeed, each finite truncation is
periodic on the integers, and uniform convergence justifies passage to
the limit in the means.
\end{proof}

\section{Recovering the constants from Getz's residues}\label{sec:getz}
We identify the leading constant for every soluble form in an even number
of variables by comparing our count with Getz's asymptotic for a fixed
Schwartz function. On a split surface the comparison gives both
coefficients. For the leading term it suffices to compare
the smooth count with the counts in two nested cubes. To identify the
coefficient below the logarithmic term on a split surface, we instead
average the uniform two-term formula for nearby boxes.

\subsection{The residue formula for a fixed test function}
We specify the test function and measures in Getz's formula. For even
$n\ge4$ and a Schwartz function $f$ on $\R^n$, put
\[
 M_f(X)=\sum_{\substack{x\in\Z^n\\ Q(x)=0}}f(x/X),\qquad
 \mathcal Q^\vee\coloneqq\{\xi\in\Q^n:\xi^tJ^{-1}\xi=0\},\qquad
 \Delta\coloneqq(-1)^{n/2}\det J.
\]
On the rational adeles $\A$, take $\Phi(x,y,w)$ with real and finite
components
\[
 \Phi_\infty(x,y,w)\coloneqq 2\pi y^2 e^{-\pi(x^2+y^2)}f(w),\qquad
 \Phi_{\rm fin}\coloneqq\one_{\widehat\Z^{2+n}},\qquad
 \widehat\Z\coloneqq\prod_p\Z_p.
\]
The auxiliary factor vanishes at $y=0$, and at $x=0$ its integral in
$y$ equals one by integration by parts. Write
$\Phi^{\rm sw}(x,y,w)\coloneqq\Phi(y,x,w)$.

The additive character $\psi$ has real component $e(-x)$. Its component
at $p$ is $e(r)$, where $r\in\Z[1/p]$ satisfies $x-r\in\Z_p$. We use
Lebesgue measure at infinity and additive measures of unit-ball mass one
at the finite places. The multiplicative measures are $\dd t/|t|$ at
infinity and $(1-p^{-1})^{-1}\dd t/|t|_p$ at $p$. Write $|t|_{\A}$ for
the product of the normalized local absolute values. For $\xi\in\Q^n$
define, by meromorphic continuation from $\Re s>1$,
\begin{equation}\label{eq:residue}
 R_\xi(f,s)\coloneqq\int_{\A^\times}\int_{\A^n}
 (\Phi-\Phi^{\rm sw})(Q(w)/t,t,w)\psi(\xi^tw/t)|t|_{\A}^s
 \dd w\dd^\times t.
\end{equation}
We also put $\Lambda(s)\coloneqq\pi^{-s/2}\Gamma(s/2)\zeta(s)$.

We use \cite[Theorem~1.1, \S\S1.1--1.3, 2.1, 2.3 and 3.1]{Getz}
with the measures of \cite[\S2.3]{Getz}. The rational form in
\eqref{eq:model} is nondegenerate, the number of variables is even and
at least four, and the finite test restricts the count to the full
integral lattice. For each fixed $f$ and each $\eps>0$, the following
expressions equal $M_f(X)$ up to $O_{Q,f,\eps}(X^{n/2-1+\eps})$.
If $\Delta$ is not a square, the expression is
\[
 X^d\Res_{s=-1}R_0(f,s).
\]
If $\Delta$ is a square and $n>4$, it is
\[
 X^d\Res_{s=-1}R_0(f,s)
 +X^{n/2}\sum_{\xi\in\mathcal Q^\vee}\Res_{s=1-n/2}R_\xi(f,s).
\]
If $\Delta$ is a square and $n=4$, it is $A_fX^2\log X+C_fX^2$, where
\begin{equation}\label{eq:AC}
 A_f\coloneqq\lim_{s\to-1}\frac{R_0(f,s)}{\Lambda(s+2)^2},\qquad
 C_f\coloneqq\sum_{\xi\in\mathcal Q^\vee}\Res_{s=-1}R_\xi(f,s).
\end{equation}
Both sums over the reciprocal cone $\mathcal Q^\vee$ include the zero vector
once. At a pole $s_0$, even a double pole, the residue denotes the
coefficient of $(s-s_0)^{-1}$.

\subsection{Passage to the closed cube}
We take the large-height limit with the test function fixed before
letting its support approach the cube. The two families of test functions
below correspond to the two comparisons with sharp counts.

\begin{proposition}\label{prop:getz}
Let $0<\eta<1/2$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Under the hypotheses of Theorem~\ref{thm:main} with $n$ even,
let $f_\eta$ be smooth, supported in $C$, equal to one on $(1-\eta)C$
and such that $0\le f_\eta\le1$. Then
\begin{equation}\label{eq:cres}
 c=\frac1{2\zeta(d)}\lim_{\eta\downarrow0}\Res_{s=-1}R_0(f_\eta,s).
\end{equation}
\item Under the hypotheses of Theorem~\ref{thm:split}, let $\nu_\eta$
be a product probability measure with smooth densities compactly supported
in $(1-\eta,1+\eta)$ in each coordinate. Set
\[
 f_\eta(y)\coloneqq\int\one_{q_h(y)\le1}\dd\nu_\eta(h),\qquad
 Z\coloneqq\zeta(2),\qquad Z'\coloneqq\zeta'(2).
\]
Then
\begin{equation}\label{eq:abres}
 a=\lim_{\eta\downarrow0}\frac{A_{f_\eta}}{2Z},\qquad
 b=\lim_{\eta\downarrow0}\left(\frac{C_{f_\eta}}{2Z}
                      -\frac{Z'A_{f_\eta}}{2Z^2}\right).
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
For \eqref{eq:cres} one may take products of one-dimensional cutoffs.
The argument uses only the stated bounds and support conditions.
Decomposing nonzero vectors by their content and accounting for both
primitive representatives gives
\[
 R_Q(X)=1+2\sum_{k\le X}N(X/k).
\]
By Theorem~\ref{thm:main}, $N(Y)\ll_Q Y^d$ for $Y\ge1$. After division
by $X^d$ the summands are thus dominated by a constant times $k^{-d}$,
and $R_Q(X)/X^d\to2\zeta(d)c$. For fixed $\eta$ we have
\[
 R_Q((1-\eta)X)\le M_{f_\eta}(X)\le R_Q(X).
\]
By Getz's formula, $M_{f_\eta}(X)/X^d$ tends to the residue in
\eqref{eq:cres}. Indeed, $n/2<d$ for $n>4$, and in dimension four the
hypotheses of Theorem~\ref{thm:main} put us in the nonsquare case, with
no other term of order $X^2$. Choosing $\eps$ small enough makes the
error $o(X^d)$. The residue therefore lies between
$(1-\eta)^d2\zeta(d)c$ and $2\zeta(d)c$, proving \eqref{eq:cres} as
$\eta\downarrow0$.

For \eqref{eq:abres}, the condition $q_h(y)\le1$ means that
$h_i\ge|y_i|$ for every $i$. Thus $f_\eta$ is a product of the smooth
tail functions of the marginal measures evaluated at $|y_i|$. Each
factor is constant near $y_i=0$ and vanishes for $|y_i|\ge1+\eta$, so
$f_\eta$ is smooth and compactly supported. Write $\bar a$ and $\bar b$
for the $\nu_\eta$-averages of $a(h)$ and $b(h)$ in \eqref{eq:ab}.
Every nonzero integral vector satisfies $q_h(x)\ge1/2$ on the support
of $\nu_\eta$. Decomposition by content and Proposition~\ref{prop:split}
therefore give
\begin{align*}
 M_{f_\eta}(X)&=1+2\sum_{k\le2X}\int N_h(X/k)\dd\nu_\eta(h)\\
 &=2Z\bar a X^2\log X+2(Z\bar b+Z'\bar a)X^2+O_Q(X^{3/2}\log(2X)).
\end{align*}
Here the box estimate extends uniformly to $Y\ge1/2$ with error
$O_Q(Y^{3/2}\log(2+Y))$, since the counts and coefficients are bounded
on the remaining compact range. The errors sum by convergence of
$\sum k^{-3/2}$. Extending the main sums to infinity introduces an error
$O_Q(X\log(2X))$ by the tail bound for $\sum(1+\log k)/k^2$. The sign
of the derivative term follows from
\[
 \sum_{k\ge1}\frac{\log(X/k)}{k^2}=Z\log X+Z'.
\]

For fixed $\eta$, compare first the coefficients of $X^2\log X$ and
then those of $X^2$ with Getz's formula \eqref{eq:AC}. The errors in
both expansions are $o(X^2)$ for $0<\eps<1$, so
\[
 A_{f_\eta}=2Z\bar a,\qquad C_{f_\eta}=2Z\bar b+2Z'\bar a.
\]
Solving for $\bar b$ gives the minus sign in \eqref{eq:abres}. By
continuity in Proposition~\ref{prop:split}, the averages tend to $a$
and $b$ as $\eta\downarrow0$. This proves \eqref{eq:abres} and the
residue assertion of Theorem~\ref{thm:split}.
\end{proof}

In both comparisons the constants in the smooth error may depend on the
fixed test. In particular, on a nonsplit surface this error does not
determine the sharp correction at order $X$.

\section{Divisibility of the height in at least five variables}\label{sec:sectors}
We prove Theorem~\ref{thm:obstruction} for $n\ge5$ by computing the
proportion of heights divisible by a good prime
$p$. A constant second coefficient would force this proportion to be
$1/p$. To compute it independently, we separate the points according to
which coordinate attains the maximum. In the region where $|x_i|$ alone
is maximal, divisibility of the height is the single condition $p\mid x_i$
on a primitive representative.

For a nondegenerate quadratic form $F$, let $\tau_F$ be the measure on
its real zero cone given away from the origin by
$\dd S(x)/\|\nabla F(x)\|_2$, where $\dd S$ is Euclidean surface area.
Give the origin mass zero. Define the sectors and their weights by
\begin{equation}\label{eq:sectors}
 C_i\coloneqq\{x\in C:|x_i|>|x_j|\text{ for all }j\ne i\},\qquad
 \lambda_i\coloneqq\tau_Q(C_i)/\tau_Q(C).
\end{equation}
For good $p$, let $Z_p$ count all zeros of $Q$ in $\F_p^n$ and let
$Z_{p,i}$ count those with $x_i=0$. Both counts include the origin.

\begin{lemma}\label{lem:sector}
Suppose that $Q$ is soluble and $n\ge5$. The weights in \eqref{eq:sectors}
sum to one. For each good prime $p$, the proportion of points counted by
$N(B)$ whose height is divisible by $p$ tends as $B\to\infty$ to
\begin{equation}\label{eq:deltaheight}
 \delta_p=\sum_{i=1}^n\lambda_i\frac{Z_{p,i}-1}{Z_p-1}.
\end{equation}
\end{lemma}
\begin{proof}
We first count integral vectors of all contents. At level zero,
\cite[Theorem~1.3 and (1.7), (1.9)--(1.12)]{VDKM} gives
\begin{equation}\label{eq:smooth}
 \sum_{\substack{x\in\Z^n\\F(x)=0}}f(x/Y)
 =Y^d\tau_F(f)\prod_\ell\sigma_\ell(F)+O_{F,f}(Y^{n/2+1/4})
\end{equation}
for $Y\ge1$, a quadratic form $F$ in $n\ge5$ variables with nonsingular
integral symmetric Hessian of even diagonal, and a fixed real
$f\in C_c^\infty(\R^n)$. Here $\tau_F(f)$ denotes the integral of $f$
against $\tau_F$. The factors $\sigma_\ell(F)$ are the limits in
\eqref{eq:local} with $F$ in place of $Q$, by the same orthogonality
calculation as in the proof of Lemma~\ref{lem:positive}. The level
condition holds since $Y^2\cdot0$ is integral. The required weighted
derivative norms are finite, and the admissible choice $\eps=1/4$ gives
$n/2+1/4<d$.

Let $L_{p,i}$ multiply coordinate $i$ by $p$ and leave the others fixed.
We apply \eqref{eq:smooth} both to $Q$ and to $F=Q\circ L_{p,i}$. The
Hessian $L_{p,i}^tJL_{p,i}$ of $F$ is integral with even diagonal and
has determinant $p^2\det J\ne0$. For $Q$ we need the leading asymptotic
on $C$ and $C_i$, and for $F$ on their inverse images under $L_{p,i}$.

For either form the cone measure is locally finite. An annulus away
from zero has finite mass, and dilation by $r>0$ multiplies the mass by
$r^{n-1}/r=r^d$, so the masses of dyadic annuli near zero are summable.
Solubility gives a regular zero in the interior of $C$ after scaling,
whence $\tau_Q(C)>0$. Each boundary under consideration lies in a finite
union of affine hyperplanes. Where the cone normal and a hyperplane
normal are linearly independent, the intersection has codimension one
in the smooth cone. Where they are parallel, the point lies on a fixed
line because the Hessian is invertible. Both sets have cone measure zero.
In particular the ties $|x_i|=|x_j|$ for $i\ne j$ have measure zero,
so $\sum_i\lambda_i=1$.

To pass from \eqref{eq:smooth} to each of these sets, enlarge the set
by a distance $\delta_1>0$ and, separately, remove its inner boundary layer
of width $\delta_1$. Convolving the two indicators with a smooth probability
density supported in a ball of radius less than $\delta_1$ gives a majorant
and a minorant. Their difference is supported within distance $2\delta_1$
of the boundary, so its cone integral tends to zero by local finiteness
and the null boundary. Dividing by $Y^d$, taking $Y\to\infty$ first and
then $\delta_1\downarrow0$ proves the asserted leading limits. In particular
the number of vectors with a tie for the maximum is $o(Y^d)$.

The integral vectors in $YC_i$ satisfying $p\mid x_i$ are precisely
the images under $L_{p,i}$ of integral vectors in $YL_{p,i}^{-1}C_i$.
We compute the change in the real and finite factors separately.
On a tangent plane with unit normal $\mathbf n$, the area multiplier
under $L_{p,i}$ is $|\det L_{p,i}|\,\|L_{p,i}^{-t}\mathbf n\|_2$.
Indeed, complete an orthonormal tangent basis by $\mathbf n$ and take
the determinant after applying $L_{p,i}$. The transformed tangent space
has normal $L_{p,i}^{-t}\mathbf n$. Its scalar product with
$L_{p,i}\mathbf n$ is one, so the height of $L_{p,i}\mathbf n$ above
this space is $1/\|L_{p,i}^{-t}\mathbf n\|_2$.
Taking $\mathbf n=\nabla F/\|\nabla F\|_2$ and using
$\nabla F=L_{p,i}^t(\nabla Q)\circ L_{p,i}$, we obtain
\[
 \tau_F(L_{p,i}^{-1}C_i)=p^{-1}\tau_Q(C_i).
\]
At $\ell\ne p$ the map $L_{p,i}$ is invertible modulo $\ell^k$. Modulo $p^k$
its image consists of the vectors with $p\mid x_i$, each with exactly
$p$ preimages. Thus $\sigma_p(F)=p\sigma_{p,i}$, where $\sigma_{p,i}$
is the limit in \eqref{eq:local} for $Q$ with the additional restriction
$p\mid x_i$. The real and finite multipliers cancel. The restricted and
unrestricted leading constants in $C_i$ for all integral vectors are
therefore, respectively,
\[
 \tau_Q(C_i)\prod_{\ell\ne p}\sigma_\ell(Q)\cdot\sigma_{p,i},\qquad
 \tau_Q(C_i)\prod_{\ell\ne p}\sigma_\ell(Q)\cdot\sigma_p(Q).
\]

We now impose primitivity by M\"obius inversion. In the term $x=ay$ the
sector is unchanged. The condition $p\mid x_i$ becomes $p\mid y_i$ if
$p\nmid a$ and is automatic if $p\mid a$. Omit the origin and set the
nonzero count equal to zero below height one. After division by $B^d$,
the bound $R_Q(Y)\ll_Q Y^d$ for $Y\ge1$ dominates the summands by a
constant times $a^{-d}$, so we may take the limit term by term. The
factors away from $p$ are common to the two counts. At $p$ the terms
with $p\mid a$ subtract $p^{-d}\sigma_p(Q)$ in both, giving the factors
\[
 \sigma_{p,i}-p^{-d}\sigma_p(Q),\qquad (1-p^{-d})\sigma_p(Q).
\]

The subtracted density is exactly that of vectors reducing to zero
modulo $p$. For $k\ge2$, writing $x=py$ leaves the congruence
$Q(y)\equiv0\pmod{p^{k-2}}$ with $y$ taken modulo $p^{k-1}$. Each
solution modulo $p^{k-2}$ therefore gives $p^n$ choices, with normalized
multiplier $p^{n-2(n-1)}=p^{-d}$. Every nonzero zero modulo $p$ has
nonzero gradient since $p$ is good. At each lifting step the next digit
satisfies one nontrivial linear equation, giving exactly $p^{n-1}$
choices. Hence the two primitive factors at $p$ are
\[
 \frac{Z_{p,i}-1}{p^{n-1}},\qquad \frac{Z_p-1}{p^{n-1}},
\]
and the latter is positive by Lemma~\ref{lem:test}. Both signs of a
primitive representative satisfy the same restrictions. Summing over
sectors and dividing by the positive unrestricted leading coefficient
now gives \eqref{eq:deltaheight}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:obstruction} for $n\ge5$]
Suppose that \eqref{eq:impossible} holds. Subtraction at consecutive
integers gives
\[
 N(m)-N(m-1)=dc\,m^{d-1}+o(m^{d-1}),
\]
since the difference of the terms with coefficient $b_0$ is
$O(m^{d-2})$. For fixed $p$, integral comparison gives
\[
 \sum_{\substack{m\le B\\p\mid m}}m^{d-1}
 =p^{d-1}\sum_{j\le B/p}j^{d-1}
 =\frac{B^d}{dp}+O_p(B^{d-1}).
\]
The sum of the remainders is $o_p(B^d)$, since beyond a fixed threshold
their absolute values are bounded by an arbitrarily small multiple of
$m^{d-1}$. Summing the differences over these heights and dividing by
$N(B)\sim cB^d$ gives $\delta_p=1/p$ for every good prime.

We show that this equality can hold for only finitely many good primes.
Over $\F_p$ for odd $p$, a quadratic form of rank $r$ in $b$ variables
has
\[
 \begin{cases}
 p^{b-1} & \text{if $r$ is odd},\\
 p^{b-1}\pm(p-1)p^{b-1-r/2} & \text{if $r$ is even}
 \end{cases}
\]
zeros. Indeed, diagonalize on a complement of the radical, with nonzero
coefficients $a_1,\ldots,a_r$, and average the additive phase over
$t\bmod p$. The term $t=0$ contributes $p^{b-1}$ after division by $p$.
For $t\ne0$ the sum before division is
$p^{b-r}\prod_{j=1}^r G_1(ta_j)$. By the Gauss sum identities in the
proof of Lemma~\ref{lem:arithmetic}, the dependence on $t$ is through
the $r$th power of the Legendre symbol. For odd $r$ the sum over units
vanishes. For even $r$ each product is $\pm p^{r/2}$ with the same sign
for every unit, giving the stated formula.

At a good prime the full rank is $n$. The radical of the restriction
to $x_i=0$ lies in the orthogonal line to this hyperplane, so the
restricted rank is $n-1$ or $n-2$. If $\delta_p=1/p$ for infinitely
many good primes, we can choose an infinite subsequence on which all
these ranks and signs are fixed. On that subsequence write
\[
 Z_p=p^{n-1}+(p-1)\Pi(p),\qquad
 Z_{p,i}=p^{n-2}+(p-1)\Pi_i(p),
\]
where each polynomial is zero or a signed monomial. In particular,
$\Pi(0)=0$, since for even $n\ge5$ the exponent $n-1-n/2$ is positive.
By \eqref{eq:deltaheight} and $\sum_i\lambda_i=1$, the equality
$p\sum_i\lambda_i(Z_{p,i}-1)=Z_p-1$ reduces after division by $p-1$ to
\[
 p\sum_i\lambda_i\Pi_i(p)-\Pi(p)=1.
\]
An equality of polynomials at infinitely many arguments is an identity,
but at zero its left side vanishes. Thus $\delta_p\ne1/p$ for all
sufficiently large primes, contradicting \eqref{eq:impossible}.
\end{proof}

\section{Unbounded shells on a nonsplit surface}\label{sec:norm}
We prove that the number of points of height exactly $m$ is not $O_Q(m)$
when $n=4$, $Q$ is soluble and $\det J$ is not a rational square.
Such a bound would give $O_Q(B^2/d_0)$ points with $H\le B$ and
$d_0\mid H$ for every positive integer $d_0$. By choosing $d_0$ suitably
and then taking $B$ large, we can exceed any fixed multiple of $B^2/d_0$
in a single sector where one coordinate is strictly largest in absolute
value. In that sector
we can test divisibility of the height at several primes by reducing
one binary Hermitian form modulo each of them.

\subsection{Parameters over a quadratic field}
We parametrize the rational points by the projective line over the
quadratic field of the determinant. Let $D_*$ be the squarefree integer
representing the square class of $\det J$, and put
$K_*\coloneqq\Q(\sqrt{D_*})$. Fix an integral basis $1,\omega$ of its
ring of integers $\OO$. We write $\bar z$ for conjugation,
$\Nm z\coloneqq z\bar z$ for the field norm and $[z]_1,[z]_\omega$
for the coordinates of $z$ in this basis.

Splitting off a hyperbolic plane as in Lemma~\ref{lem:test} leaves a
binary form $a_1s^2+a_2t^2$ with $-a_1a_2$ in the class of $D_*$.
Thus $-a_2/a_1$ is $D_*$ times a rational square. Rescaling $t$ and
one hyperbolic coordinate over $\Q$, we obtain the equation
\[
 uv=\Nm\xi,\qquad \xi=s+t\sqrt{D_*}.
\]
In the coordinates $(u,v,[\xi]_1,[\xi]_\omega)$ we may take
$u=\Nm\alpha$, $v=\Nm\beta$ and $\xi=\alpha\bar\beta$. Clearing
denominators in the change back to the original coordinates gives an
integral matrix $A$ of nonzero determinant and the parametrization
\begin{equation}\label{eq:normmap}
 \begin{aligned}
 \PP^1(K_*)&\longrightarrow\{Q=0\}(\Q),\qquad
 [\alpha:\beta]\longmapsto [\mathsf{X}(z)],\\
 z&\coloneqq(\alpha,\beta)^t,\qquad \mathsf{X}(z)\coloneqq A P_*(z),\\
 P_*(z)&\coloneqq(\Nm\alpha,\Nm\beta,[\alpha\bar\beta]_1,
                         [\alpha\bar\beta]_\omega)^t.
 \end{aligned}
\end{equation}
Scaling $z$ by $\lambda\in K_*^\times$ multiplies $\mathsf{X}(z)$ by
$\Nm\lambda$. To invert the map in the norm coordinates, take
$[\xi/v:1]$ if $v\ne0$, since $\Nm(\xi/v)=u/v$. If $v=0$, then
$\Nm\xi=0$ forces $\xi=0$, and the unique parameter is $[1:0]$.
Thus \eqref{eq:normmap} is a bijection.

To choose integral representatives we use the ideal, class group and
unit theorems for number fields
\cite[Theorems~3.7, 3.20, 4.4 and 5.1, Propositions~4.1--4.2]{Milne}.
Nonzero fractional ideals are invertible and factor uniquely into prime
ideals. The ideal class group is finite. The absolute ideal norm, given
on integral ideals by $\Nm\mathfrak a\coloneqq[\OO:\mathfrak a]$, is
multiplicative and satisfies $\Nm((\lambda))=|\Nm\lambda|$. In our
quadratic field we also have
\[
 \mathfrak b\overline{\mathfrak b}=(\Nm\mathfrak b)\OO.
\]
Indeed, above a split prime $p$ the two conjugate primes have norm $p$
and product $p\OO$. Above a ramified prime the unique prime has norm
$p$ and square $p\OO$, whereas at an inert prime $p\OO$ itself is
prime of norm $p^2$.

Fix one integral ideal $\mathfrak b$ in each class. For a parameter
$[\alpha:\beta]$, the class of $\alpha\OO+\beta\OO$ is independent of
the representative. We may therefore scale the pair to generate the
chosen ideal $\mathfrak b$ in this class. Two such pairs differ by a
common unit, since $\lambda\mathfrak b=\mathfrak b$ implies
$\lambda\OO=\OO$ by invertibility.

For $z\in\mathfrak b\times\mathfrak b$ put
$\mathsf{X}_{\mathfrak b}(z)\coloneqq \mathsf{X}(z)/\Nm\mathfrak b$. This vector is
integral because all products of an entry of $z$ with a conjugate entry
belong to $(\Nm\mathfrak b)\OO$. If the entries generate $\mathfrak b$,
the four products generate this whole ideal. In particular,
$P_*(z)/\Nm\mathfrak b$ is primitive. A common prime divisor $p$ of its
coordinates would put both norms and $\alpha\bar\beta$, hence also
$\bar\alpha\beta$, in $p(\Nm\mathfrak b)\OO$. Applying $\adj(A)$ to
$\mathsf{X}_{\mathfrak b}(z)$ now shows that its content divides
$M_*\coloneqq|\det A|$.

For a generating pair, the content of $\mathsf{X}_{\mathfrak b}(z)$ thus depends
only on the residue $r$ of the pair modulo $M_*\mathfrak b$ in each
entry. It is
\begin{equation}\label{eq:gideal}
 g_{\mathfrak b}(r)\coloneqq
 \gcd\bigl(M_*,\mathsf{X}_{\mathfrak b,1}(r),\ldots,\mathsf{X}_{\mathfrak b,4}(r)\bigr).
\end{equation}
This gcd is defined on every residue class. In fact, changing either
entry by an element of $M_*\mathfrak b$ changes each product by an
element of $M_*(\Nm\mathfrak b)\OO$, so $\mathsf{X}_{\mathfrak b}$ is unchanged
modulo $M_*$. We say that a pair generates $\mathfrak b$ locally at a
prime ideal $\mathfrak p$ if its entries do not both lie in
$\mathfrak p\mathfrak b$. A residue $r$ is \emph{admissible} if this
holds at every $\mathfrak p\mid M_*\OO$.

We count each unit orbit once by giving its representatives weights
of sum one. For imaginary quadratic $K_*$ we take
$w_*(z)\coloneqq1/|\OO^\times|$. For real quadratic $K_*$ the absolute
value in the first embedding maps $\OO^\times$ onto $\eps_*^{\Z}$ for
some $\eps_*>1$, with kernel $\{\pm1\}$, by the unit theorem. Write
$z_+,z_-$ for the two embedded pairs and $r_+,r_-$ for their Euclidean
lengths. Fix a smooth function $\rho_*$ supported on $[-1,1]$ and
positive on $(-1,1)$. For $r_+r_->0$ put
\begin{equation}\label{eq:unitweight}
 t_*\coloneqq\frac{\log(r_+/r_-)}{2\log\eps_*},\qquad
 w_*(z)\coloneqq\frac{\rho_*(t_*)}{2\sum_{j\in\Z}\rho_*(t_*+j)}.
\end{equation}
Set $w_*(z)=0$ in the real quadratic case if either embedded pair
vanishes. A unit of first absolute value $\eps_*^j$ has second absolute
value $\eps_*^{-j}$, so it translates $t_*$ by $j$. Each translation
occurs twice. Hence in either field the sum of $w_*$ over the unit
orbit of any nonzero pair in $K_*^2$ is one.

On $(K_*\otimes_\Q\R)^2$ the weight is smooth off the origin and
homogeneous of degree zero under positive real dilations. On its support,
with $|z|$ denoting Euclidean length in the embedding space, we have
\[
 \norm{\mathsf{X}_{\mathfrak b}(z)}\asymp_{\mathfrak b,Q}|z|^2.
\]
In the real quadratic case, \eqref{eq:unitweight} restricts $r_+/r_-$
to $[\eps_*^{-2},\eps_*^2]$ away from zero. In particular the weight
vanishes near every nonzero pair with one embedded pair zero. The four
coordinates of $P_*$ are invertible real linear combinations of the
entries of $z_+z_-^t$, whose Euclidean length as a four-vector is
$r_+r_-\asymp r_+^2+r_-^2$. In the imaginary quadratic case the first
two coordinates are $|\alpha|^2$ and $|\beta|^2$, and
$|\alpha\bar\beta|\le (|\alpha|^2+|\beta|^2)/2$. In both cases the
comparison follows by invertibility of $A$.

\subsection{A sector of positive volume}
We choose a coordinate that realizes the height on a set of parameters
of positive volume. The strict $i$-sector consists of points with
$|\mathsf{X}_i(z)|>|\mathsf{X}_j(z)|$ for every $j\ne i$. For a generating pair of
residue $r$ in this sector the height is
$|\mathsf{X}_{\mathfrak b,i}(z)|/g_{\mathfrak b}(r)$. Accordingly, define
\begin{equation}\label{eq:sectorvol}
 \mathfrak C_i\coloneqq
 \sum_{\mathfrak b}\ \sum_{r\ \mathrm{admissible}}
 \frac{1}{\covol((M_*\mathfrak b)\times(M_*\mathfrak b))}
 \int_{\substack{\norm{\mathsf{X}_{\mathfrak b}(z)}\le g_{\mathfrak b}(r)\\
 |\mathsf{X}_i(z)|>|\mathsf{X}_j(z)|\ (j\ne i)}}w_*(z)\dd z,
\end{equation}
where $\mathfrak b$ runs over the chosen ideals and we use the same
Lebesgue measure for volume and covolume. The norm comparison bounds
the support of each integrand.

We have $\sum_i\mathfrak C_i>0$. To see that ties have measure zero,
first note that the coordinates of $P_*$ are linearly independent as
real polynomials. In a linear relation, setting first $\beta=0$ and then
$\alpha=0$ eliminates the two norm coefficients. Taking $\beta=1$ and
varying $\alpha$ eliminates the other two. Thus each $\mathsf{X}_i\pm \mathsf{X}_j$ with
$i\ne j$ is a nonzero polynomial, since $A$ is invertible. For any
chosen $\mathfrak b$, a $\Z$-basis of $\mathfrak b$ gives a generating
pair and hence an admissible residue. For this residue the norm bound
in \eqref{eq:sectorvol} holds on a small ball about zero, where $w_*$
is positive on an open set of directions. Removing the ties leaves
positive weighted volume. Fix $i$ with $\mathfrak C_i>0$.

\subsection{Local divisibility of the height}
The rank of the Hermitian form representing $\mathsf{X}_i$ determines which
primes we use. Indeed, for $u=\alpha\bar\beta$ we have
\[
 [u]_1=\frac{\omega\bar u-\bar\omega u}{\omega-\bar\omega},\qquad
 [u]_\omega=\frac{u-\bar u}{\omega-\bar\omega}.
\]
In each expression the coefficients of $u$ and $\bar u$ are conjugate.
Thus $\mathsf{X}_i(z)=z^tH_i\bar z$ for a Hermitian matrix $H_i$ over $K_*$ of
rank one or two. Exclude the primes dividing $2M_*$, the field
discriminant or any $\Nm\mathfrak b$ in our list. Also exclude primes
dividing a common denominator of $H_i$ or the norm of a fixed nonzero
minor of maximal rank after clearing denominators. The rank then stays
the same modulo every prime ideal over a remaining prime. In rank one
we use the remaining split primes, and in rank two the remaining inert
primes. Let $d_0$ be any fixed squarefree product of primes so chosen.

For a generating pair in the strict $i$-sector we have
\[
 d_0\mid H\quad\Longleftrightarrow\quad
 \mathsf{X}_{\mathfrak b,i}(z)\equiv0\pmod p\quad\text{for every }p\mid d_0,
\]
since $g_{\mathfrak b}(r)$ divides $M_*$. At each such $p$, inclusion
induces an isomorphism $\mathfrak b/p\mathfrak b\simeq\OO/p\OO$
because $p\nmid\Nm\mathfrak b$. Division by $\Nm\mathfrak b$ does not
affect vanishing modulo $p$. Among all pairs of residues the fraction
generating locally at every $\mathfrak p\mid p$ is
\[
 \ell(p)\coloneqq\prod_{\mathfrak p\mid p}
                      \bigl(1-(\Nm\mathfrak p)^{-2}\bigr),
\]
since in each residue field we must omit just the zero pair.
Conditionally on local generation, the fraction with $\mathsf{X}_i(z)=0$
modulo $p$ is
\begin{equation}\label{eq:conditional}
 \delta(p)\coloneqq\begin{cases}
 (2p+1)/(p+1)^2,&\text{rank one, split }p,\\
 (p+1)/(p^2+1),&\text{rank two, inert }p.
 \end{cases}
\end{equation}

At a split prime, conjugation exchanges the two factors of
$\OO/p\OO\simeq\F_p\times\F_p$. A locally generating pair therefore
gives two independent uniform nonzero vectors in $\F_p^2$. In the first
factor we evaluate a rank-one bilinear form on these vectors, and in
the second we obtain the same value by the Hermitian symmetry. The
bilinear form is a product of two nonzero linear functionals, one on
each vector. Each vanishes with probability $(p-1)/(p^2-1)=1/(p+1)$,
so the probability that the product vanishes is $1-(p/(p+1))^2$.

At an inert prime a locally generating pair gives a uniform direction
in $\PP^1(\F_{p^2})$. The nondegenerate Hermitian form takes a nonzero
value on some vector. Indeed, if both diagonal entries vanish, setting
the second coordinate equal to one gives the trace of a nonzero
multiple of the first coordinate. The trace is onto since $p$ is odd.
Taking a vector of nonzero value and a basis of its orthogonal complement
diagonalizes the form with entries $a_1,a_2\in\F_p^\times$. An isotropic
direction $[u:v]$ then has $v\ne0$ and satisfies
$\Nm(u/v)=-a_2/a_1$ for the finite-field norm. On the cyclic group
$\F_{p^2}^\times$ the norm $x\mapsto x^{p+1}$ has kernel of order $p+1$
and image $\F_p^\times$. Thus exactly $p+1$ of the $p^2+1$ directions
are isotropic, as asserted in \eqref{eq:conditional}.

\subsection{Counting points with divisible height}
We now combine the local fractions in the chosen sector. The factor
for generation at all primes away from $M_*$ is independent of $d_0$.

\begin{lemma}\label{lem:normsector}
For each such $d_0$ the number of points of height at most $B$ in the
strict $i$-sector with $d_0\mid H$ is
\begin{equation}\label{eq:restricted}
 \mathfrak C_i Z_* B^2\prod_{p\mid d_0}\delta(p)+o_{Q,d_0}(B^2),
 \qquad Z_*\coloneqq\prod_{\mathfrak p\nmid M_*\OO}
                        \bigl(1-(\Nm\mathfrak p)^{-2}\bigr)>0.
\end{equation}
\end{lemma}
\begin{proof}
For each chosen $\mathfrak b$ we sum $w_*(z)$ over nonzero pairs in
$\mathfrak b\times\mathfrak b$ in the strict $i$-sector. We impose
local generation at the prime ideals over $M_*d_0$ and the vanishing
conditions at $p\mid d_0$. For a pair of residue $r$ modulo
$M_*\mathfrak b$ we impose the bound
$\norm{\mathsf{X}_{\mathfrak b}(z)}\le B g_{\mathfrak b}(r)$ even before testing
generation at the remaining primes. Once the pair generates
$\mathfrak b$, this is exactly the height bound by \eqref{eq:gideal}.

For the remaining generation conditions we insert the indicator
\[
 \sum_{\substack{(\mathfrak a,M_*d_0\OO)=1\\
       z\in(\mathfrak a\mathfrak b)\times(\mathfrak a\mathfrak b)}}
       \mu_{K_*}(\mathfrak a),
\]
where $\mathfrak a$ runs over nonzero integral ideals. The ideal
M\"obius function is zero on multiples of prime squares and equals
$(-1)^j$ on a product of $j$ distinct prime ideals. The ideals in the
sum are the divisors prime to $M_*d_0$ of the nonzero integral ideal
$(\alpha\OO+\beta\OO)\mathfrak b^{-1}$. Expansion over its prime
divisors gives one if the pair generates at all remaining primes and
zero otherwise. For fixed $B$ only finitely many pairs have nonzero
weight under the norm bound, and each has finitely many such divisors.
We may therefore sum over $\mathfrak a$ first.

Fix $\mathfrak a$ and write $\mathfrak a\mathfrak b=\lambda\mathfrak c$,
where $\mathfrak c$ is the chosen representative of this ideal class.
Under $z=\lambda y$ the pair $y$ runs over
$\mathfrak c\times\mathfrak c$. Since
$|\Nm\lambda|\Nm\mathfrak c=\Nm\mathfrak a\,\Nm\mathfrak b$, we have
\begin{equation}\label{eq:idealchange}
 \mathsf{X}_{\mathfrak b}(\lambda y)=\sgn(\Nm\lambda)\Nm\mathfrak a\,\mathsf{X}_{\mathfrak c}(y).
\end{equation}
The strict sector is unchanged. The multiplier is prime to $M_*d_0$,
so the gcd in \eqref{eq:gideal} and all vanishing conditions are
unchanged as well. For $\mathfrak p\mid M_*d_0\OO$ we have
\[
 \mathfrak p\mathfrak b\cap\mathfrak a\mathfrak b
   =\mathfrak p\mathfrak a\mathfrak b
   =\lambda\mathfrak p\mathfrak c,
\]
where the first equality follows from coprimality. Thus an entry of
$z$ lies in $\mathfrak p\mathfrak b$ precisely when the corresponding
entry of $y$ lies in $\mathfrak p\mathfrak c$. This proves invariance
of the local generation conditions.

As $\mathfrak b$ varies, $\mathfrak c$ runs through the same list once,
since multiplication by the class of $\mathfrak a$ permutes the ideal
classes. We may also replace $w_*(\lambda y)$ by $w_*(y)$ in the sum.
Indeed, all conditions are invariant under common multiplication by a
unit, and each weight sums to one on every nonzero unit orbit. By
\eqref{eq:idealchange} the new height bound has scale
$B/\Nm\mathfrak a$. Even for a nongenerating pair, division of the
nonzero integral vector $\mathsf{X}_{\mathfrak c}(y)$ by the gcd in
\eqref{eq:gideal} leaves a nonzero integral vector. Its maximum norm is
at least one, so only $\Nm\mathfrak a\le B$ contributes.

Put $R_{\mathfrak a}\coloneqq(B/\Nm\mathfrak a)^{1/2}$. For each admissible residue
the new region is the dilation by $R_{\mathfrak a}$ of the corresponding region in
\eqref{eq:sectorvol}, since $\mathsf{X}_{\mathfrak c}$ is quadratic and the
sector is invariant under dilation. The weight is unchanged by this
dilation. Within each pair lattice coset modulo $M_*\mathfrak c$, the
Chinese remainder theorem gives a fraction
$\prod_{p\mid d_0}\ell(p)\delta(p)$ of the finer cosets modulo
$M_*d_0\mathfrak c$ satisfying the extra conditions. This fraction is
independent of the admissible residue and of $\mathfrak c$.

On each finer coset the weighted sum divided by $R_{\mathfrak a}^4$ converges to the
weighted volume divided by the covolume of that coset's lattice. These
are Riemann sums in four real dimensions for a bounded, compactly
supported function. Its possible discontinuities lie at the origin and
on the finitely many polynomial boundaries of measure zero from the
sector and norm inequalities. Thus for fixed $\mathfrak a$ the sum over
the list, divided by $R_{\mathfrak a}^4$ and before multiplication by
$\mu_{K_*}(\mathfrak a)$, tends to
\[
 \mathfrak C_i\prod_{p\mid d_0}\ell(p)\delta(p).
\]
After the replacement of the weight all these normalized sums are
uniformly bounded for $R_{\mathfrak a}\ge1$, by counting lattice points in the
$R_{\mathfrak a}$-dilate of a fixed box for each of the finitely many ideals.

Since $R_{\mathfrak a}^4/B^2=(\Nm\mathfrak a)^{-2}$, the contribution after division
by $B^2$ is $O_{Q,d_0}((\Nm\mathfrak a)^{-2})$. This majorant is
summable, as the Euler product for $\sum_{\mathfrak a}
(\Nm\mathfrak a)^{-2}$ is bounded by $\zeta(2)^2$ in a quadratic field.
In particular $Z_*>0$. By absolute convergence,
\[
 \sum_{(\mathfrak a,M_*d_0\OO)=1}
       \frac{\mu_{K_*}(\mathfrak a)}{(\Nm\mathfrak a)^2}
 =\prod_{\mathfrak p\nmid M_*d_0\OO}\bigl(1-(\Nm\mathfrak p)^{-2}\bigr)
 =\frac{Z_*}{\prod_{p\mid d_0}\ell(p)}.
\]
Applying dominated convergence and cancelling the factors $\ell(p)$
gives \eqref{eq:restricted}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:obstruction} for $n=4$]
Suppose that $N(m)-N(m-1)\le K_1m$ for every positive integer $m$.
The count in Lemma~\ref{lem:normsector} is then at most
\[
 K_1\sum_{\substack{m\le B\\d_0\mid m}}m
 =\frac{K_1B^2}{2d_0}+O_{K_1,d_0}(B).
\]
For each fixed $d_0$, divide by $B^2$ and let $B\to\infty$.
By \eqref{eq:restricted} we obtain
\[
 \mathfrak C_i Z_*\prod_{p\mid d_0}p\delta(p)\le \frac{K_1}{2}.
\]
The factor $\mathfrak C_i Z_*$ is positive and independent of $d_0$.
We show that the product is unbounded as $d_0$ varies.

Both the split and the inert primes of $K_*$ have divergent reciprocal
sum. To see this, consider the Dedekind zeta product for real $s>1$,
\[
 \zeta_{K_*}(s)=\prod_{\mathfrak p}
                     \bigl(1-(\Nm\mathfrak p)^{-s}\bigr)^{-1}.
\]
At every good unramified prime, factoring the quadratic equation modulo
$p$ shows that $p$ splits precisely when $D_*$ is a square modulo $p$.
Thus the Euler factor is $(1-p^{-s})^{-2}$ at a split prime and
$(1-p^{-2s})^{-1}$ at an inert prime. These agree with the factors of
$\zeta(s)\mathrm{L}(s,\chi)$ from Lemma~\ref{lem:positive}. The finitely many
exceptional factors have finite positive ratios at $s=1$. Since
$\mathrm{L}(1,\chi)>0$, the Dedekind zeta function has a simple pole there with
positive residue. Taking logarithms gives
\[
 2\sum_{p\ \mathrm{split}}p^{-s}
   =\log\frac{1}{s-1}+O(1)\qquad(s\downarrow1),
\]
because the contributions of inert primes and of higher powers are
bounded and only finitely many primes ramify. The ordinary zeta product
gives $\sum_p p^{-s}=\log(1/(s-1))+O(1)$. Subtracting the sum over split
primes and omitting the ramified primes gives the same divergent main
term for the inert sum as for the split sum. Neither divergence changes
on removing the finitely many excluded primes.

In the rank-one case of \eqref{eq:conditional}, $p\delta(p)\to2$ along
the allowed split primes. In rank two the allowed inert primes satisfy
\[
 p\delta(p)=1+\frac{p-1}{p^2+1},
\]
so $\log(p\delta(p))\sim1/p$. In either case we can choose a finite
product $d_0$ for which the preceding bound fails. This proves that the
shell quotients $(N(m)-N(m-1))/m$ are unbounded. Subtracting at
consecutive integers would give bounded quotients even under the estimate
$N(m)=cm^2+O(m)$. Thus \eqref{eq:impossible} fails. Moreover, if
$P_Q(m)$ were bounded, we would obtain that same estimate from
\eqref{eq:main} because $\mathcal E_Q(m)=o(m)$. Hence $P_Q(m)$ is
unbounded.
\end{proof}

For real cutoffs there is a simpler reason why a constant correction
cannot suffice in \eqref{eq:main}. We have $N(m+1/2)=N(m)$, whereas
the leading term increases by $dc\,m^{d-1}/2+O_Q(m^{d-2})$ between
these two cutoffs. A constant multiple of $B^{d-1}$ changes by only
$O(m^{d-2})$, so the discrepancy cannot be absorbed in an error
$o(B^{d-1})$. On a split surface, by contrast, the leading term varies
by $O_Q(B\log B)=o(B^2)$ over a unit interval, consistently with the
two constant coefficients in \eqref{eq:split}.

\section*{Acknowledgments}
We thank Tim Browning for bringing \cite{Wurzinger} to our attention.


\begin{thebibliography}{99}
\bibitem{Afif}
M.~Afifurrahman, \emph{A uniform formula on the number of integer
matrices with given determinant and height}, J. Number Theory
\textbf{281} (2026), 741--770, arXiv:2407.08191.
\bibitem{ACZ}
A.~Ayyad, T.~Cochrane and Z.~Zheng, \emph{The congruence
$x_1x_2\equiv x_3x_4\pmod p$, the equation $x_1x_2=x_3x_4$, and mean
values of character sums}, J. Number Theory \textbf{59} (1996), no.~2,
398--413.
\bibitem{CM}
J.~Chapman and A.~Mudgal, \emph{Counting $2\times2$ integer matrices with
a given determinant}, preprint, arXiv:2509.20259, 2025.

\bibitem{Getz}
J.~R.~Getz, \emph{Secondary terms in asymptotics for the number of zeros
of quadratic forms over number fields}, J. Lond. Math. Soc. (2)
\textbf{98} (2018), no.~2, 275--305, arXiv:1704.07701.

\bibitem{HB}
D.~R.~Heath-Brown, \emph{A new form of the circle method, and its
application to quadratic forms}, J. Reine Angew. Math. \textbf{481}
(1996), 149--206.

\bibitem{Jabuka}
S.~Jabuka, \emph{The concordance crosscap number and rational Witt span
of a knot}, Pacific J. Math. \textbf{318} (2022), no.~2, 375--400.
Numbering as in arXiv:2012.14801v1.

\bibitem{Milne}
J.~S.~Milne, \emph{Algebraic Number Theory}, course notes, version 3.08,
2020, \url{https://www.jmilne.org/math/CourseNotes/ANT.pdf}.

\bibitem{Schindler}
D.~Schindler, \emph{Counting rational points on hypersurfaces and higher
order expansions}, J. Number Theory \textbf{173} (2017), 332--370,
arXiv:1411.5666.

\bibitem{Schmidt}
W.~M.~Schmidt, \emph{Asymptotic formulae for point lattices of bounded
determinant and subspaces of bounded height}, Duke Math. J. \textbf{35}
(1968), no.~2, 327--339.
\bibitem{Tran}
T.~H.~Tran, \emph{Secondary terms in asymptotics for the number of zeros
of quadratic forms}, preprint, arXiv:1910.14530, 2019.
\bibitem{Wurzinger}
L.~Wurzinger, \emph{Counting primitive rank-two lattices in $\mathbb Z^4$},
preprint, arXiv:2611.35863, 2026.
\bibitem{VDKM}
S.~G.~Vl\u{a}du\c{t}, A.~V.~Dymov, S.~B.~Kuksin and A.~Maiocchi,
\emph{A refinement of Heath-Brown's theorem on quadratic forms},
Sb. Math. \textbf{214} (2023), no.~5, 627--675,
\href{https://doi.org/10.4213/sm9711e}{doi:10.4213/sm9711e}.

\end{thebibliography}
\end{document}